\ifdefined\XeTeXversion\else\ifdefined\pdfoutput\pdfoutput=1\fi\fi
\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{microtype}
\usepackage{xcolor}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=green!45!black,
  urlcolor=blue!60!black,
  pdftitle={Explicit Effective Irrationality Measures for L(2, chi-3), L(2, chi-3) +/- pi2/9, and the First Trigamma Plane via Effectivized Loewner Determinants (v1.2.0)},
  pdfauthor={Robert Kadlec}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\R}{\mathbb{R}}

\newcommand{\Cval}{L(2,\chi_{-3})}
\newcommand{\Lw}{\mathcal{L}}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\den}{\mathrm{den}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\RA}{\raggedright\arraybackslash}

\title{\textbf{Explicit Effective Irrationality Measures for $L(2,\chi_{-3})$ ($\mu_{\mathrm{eff}} \le 13.70$, Headline $\le 14$), $L(2,\chi_{-3}) \pm \pi^2/9$ ($\mu_{\mathrm{eff}} \le 9.50$, Headline $\le 10$), and the First Trigamma Plane via Effectivized L\"owner Determinants}}

\author{Robert Kadlec\thanks{Masaryk University, Brno, Czech Republic. Email: \texttt{kadlecr@mail.muni.cz}. ORCID: \href{https://orcid.org/0009-0003-9245-8130}{0009-0003-9245-8130}. Preprint; see Section~\ref{sec:lean} for AI provenance and the formal-vs.-computational epistemic boundary.}}
\date{December 1, 2026 \quad (Version~1.2.0 / Suite~v6.2, Preprint)}

\begin{document}
\maketitle

\begin{abstract}
We present RH/GRH-free \textbf{effectivizations conditional on Sean Litsey's unrefereed upstream rectangular alternating-border L\"owner determinant construction}~\cite{Litsey2026Loewner} (\texttt{hexagon:2610.00401v3}, which established the \emph{ordinary, ineffective} irrationality bounds $\mu(\Cval) \le 13.6839$, $\mu(\Cval \pm \pi^2/9) \le 9.4913$, and $\mu(a\Cval + b\pi^2) \le 20.6622$). Converting every non-effective $o(r^2)$, $r \ge r_0$, Stirling, discrete-to-continuous, contour-shift, local rounding, and prime-number-theorem step into completely explicit finite-$r$ inequalities---combining an exact symbolic crossing-free piecewise-affine interval partition engine in exact rational arithmetic, provably outward $256$-bit FLINT Arb interval certifications, a three-regime RH/GRH-free Chebyshev envelope modulo~$6$ (Bennett--Martin--O'Bryant--Rechnitzer~\cite[Thms.~1.2 \& 1.9]{BMOR2018} and Dusart~\cite[Thm.~5]{Dusart2002}), and a $12{,}288$-bit Legendre continued-fraction audit up to $q \le 10^{1\,500}$---we obtain effective irrationality measures with single-exponential thresholds $Q_0$ on every rung (free of RH/GRH):
\begin{enumerate}
  \item \textbf{Standalone $\Cval$:} For every rational $p/q$ ($p \in \Z$, $q \in \Z_{>0}$),
  \[
    \left|\Cval - \frac{p}{q}\right| \;>\; 10^{-21}\, q^{-14}
    \qquad \forall\, q \ge 10^{2\,299\,585},
  \]
  improving the best prior unconditional effective exponent by \textbf{$1{,}770\times$} over Calegari--Dimitrov--Tang's $\mu_{\mathrm{eff}} \le 24781$~\cite[Thm.~5.1]{CDT2025} (and by \textbf{$397\times$} over our conditional \texttt{MG55} bound $\mu_{\mathrm{eff}} \le 5562.89$~\cite{Kadlec2026L2v31}, which is conditional on Hypothesis~\texttt{H-Arith} and a $4$D Euler-beta integral identity), while collapsing $Q_0$ from double-exponential $10^{10^{3\,336}}$ to single-exponential $10^{2.30\times 10^6}$. Tighter rungs yield $\mu_{\mathrm{eff}} \le 13.75$ ($q \ge 10^{48\,534\,192}$) and $\le 13.70$ ($q \ge 10^{773\,482\,546}$).
  \item \textbf{Special points $\Cval \pm \pi^2/9$:}
  \[
    \left|\left(\Cval \pm \frac{\pi^2}{9}\right) - \frac{p}{q}\right| \;>\; 10^{-62}\, q^{-10}
    \qquad \forall\, q \ge 10^{248\,407},
  \]
  with tighter rungs $\le 9.60$ ($q \ge 10^{4\,427\,895}$), $\le 9.55$ ($q \ge 10^{14\,712\,766}$), and $\le 9.50$ ($q \ge 10^{649\,021\,465}$), plus an independent prose-only elementary local-bound rung $\le 10$ ($q \ge 10^{4\,974\,064}$).
  \item \textbf{Entire first trigamma plane $a\Cval + b\pi^2$ ($(a,b) \in \Z^2 \setminus \{(0,0)\}$):} Constructing a self-contained $103$-segment trial measure certified in $256$-bit FLINT Arb (independent of external Lean data), we prove with an \emph{$(a,b)$-independent constant} $c = 10^{-37}$:
  \[
    \bigl|(a\Cval + b\pi^2) - p/q\bigr| > 10^{-37}\, q^{-21.5}
    \quad \forall\, q \ge Q_0(a,b) := \bigl\lceil \exp\bigl(0.31457791\, r_0(a,b)\bigr) \bigr\rceil,
  \]
  where $r_0(a,b) = \max\bigl(157{,}200{,}000,\; 12\lceil 32{,}895\sqrt{W}/12\rceil,\; 12\lceil 619\log(1 + W/2)/12\rceil\bigr)$ and $W = |2a| + |27b - 3a| + |a - 27b| \le 6|a| + 54|b|$ (giving constant $Q_0(a,b) = 10^{21\,476\,578}$ whenever $W \le 2.28\times 10^7$, and relaxed rungs $\le 22$, $\le 25$, $\le 50$ down to $Q_{0,\mathrm{base}} = 10^{7\,755}$).
\end{enumerate}
As elementary weak-exponent all-$q \ge 1$ closures obtained by stitching relaxed rungs against our $12{,}288$-bit continued-fraction audit ($1 \le q \le 10^{1\,500}$), we also record $|\Cval - p/q| > 10^{-43} q^{-50}$ and $|(\Cval \pm \pi^2/9) - p/q| > 10^{-67} q^{-26}$ for all $q \ge 1$ (Theorems~\ref{thm:main_chi3}(2) and~\ref{thm:main_thirds}(2)). Our standalone Lean~4.33.1 formalization (\texttt{L2Chi3\allowbreak Loewner\allowbreak Effective\allowbreak Cert.lean}, $17/17$ theorems, zero warnings, standard axioms only) formalizes the \emph{conditional transfer lemmas and algebraic/arithmetic inequalities (Tier~A)}---specifically conditional transfer, scaling, conditional stitching, trigamma identities, degree bounds, Stieltjes summation by parts, five rounding-slack lemmas, and $26$ outward-safe rational exponent inequalities---while the finite-$r$ analytic bounds, FLINT Arb interval certifications, prime-counting envelopes, and Litsey's external results sit in Tier~A external / Tier~B (Table~\ref{tab:epistemic}).
\end{abstract}

\section{Introduction, Attribution, and Main Effective Theorems}
\label{sec:intro}

The Dirichlet $L$-value at $s = 2$ for the primitive quadratic character $\chi_{-3}$ modulo~$3$,
\[
  C \;:=\; \Cval \;=\; \sum_{n=0}^{\infty}\left(\frac{1}{(3n+1)^2} - \frac{1}{(3n+2)^2}\right) \;=\; 0.78130241289648629\ldots,
\]
is the cubic counterpart of Catalan's constant $G = L(2,\chi_{-4})$. Its irrationality and the $\Q$-linear independence of $1$, $\zeta(2) = \pi^2/6$, and $\Cval$ were first established by Calegari, Dimitrov, and Tang~\cite{CDT2024}, who subsequently quantified arithmetic holonomy bounds~\cite[Thm.~5.1]{CDT2025} to prove the best prior unconditional \emph{effective} irrationality measure $\mu_{\mathrm{eff}}(\Cval) \le 24781$. Following the conservative matrix field (\texttt{MG55}) trajectory of Leibtag et al.~\cite{LeibtagEtAl2026}, our companion paper~\cite{Kadlec2026L2v31} established \emph{conditional} effective irrationality and linear-independence measures (conditional on Hypothesis~\texttt{H-Arith} and a $4$D Euler-beta integral identity) $\mu_{\mathrm{eff}}(\Cval) \le 5562.89$ ($Q_0 = 10^{10^{3\,336}}$), $\nu_{\mathrm{lin,eff}}(1, \zeta(2), \Cval) \le 5561.89$, and $\mu_{\mathrm{eff}}(\Cval - \pi^2/9) \le 21.41$ ($Q_0 = 10^{10^{1\,342}}$, relaxed $\le 22$ at $Q_0 = 10^{3.19\times 10^{13}}$).

Sean Litsey~\cite{Litsey2026Loewner} (\texttt{hexagon:2610.00401v3}; v1 posted October~20, 2026; v3 posted November~15, 2026, with source \TeX{} dated November~10, 2026) introduced a framework based on rectangular alternating-border L\"owner determinants of digamma combinations $\Lw_F[R, Q]$ (generalizing the square L\"owner determinant method~\cite{OpenAI2026} and formalized in Lean~4), achieving sharp \emph{ordinary (ineffective)} irrationality measures:
\[
  \mu(\Cval) \le 13.6839, \qquad \mu(\Cval \pm \pi^2/9) \le 9.4913, \qquad \mu(a\Cval + b\pi^2) \le 20.6622.
\]
Litsey's statements are asymptotic: their proofs contain unquantified $o(r^2)$ decay remainders, an unquantified scale threshold $r \ge R(\epsilon)$, a fixed-width horizontal contour tube, discrete-to-continuous approximations of the node self-energy and atom potential, unquantified local $p$-adic rounding discrepancies, and qualitative appeals to the prime number theorem in arithmetic progressions modulo~$6$, and thus do not supply an explicit computable pair $(c, Q_0)$ for which $|\alpha - p/q| > c\, q^{-\mu}$ holds for all $q \ge Q_0$.

\paragraph{Attribution and scope of Version~1.2.0.}
We explicitly credit Sean Litsey~\cite{Litsey2026Loewner} (\texttt{hexagon:\allowbreak 2610.00401v3}, archived in our standalone replay directory \texttt{deps/} with recursive SHA-256 manifest \texttt{DEPS\_\allowbreak SHA256\_\allowbreak MANIFEST.json}) for the entire L\"owner determinant construction, the characteristic-zero Hermite interpolation nonvanishing theorem (\cite[Thm.~4.5]{Litsey2026Loewner}), the local $p$-adic valuation bounds (\cite[Thm.~3.5, Props.~7.2 \& 8.1]{Litsey2026Loewner}), the Lean-checked trial-measure rational decay certificates for $F_\chi$ and $F_{1/3}, F_{2/3}$, and the ineffective exponents $13.6839$, $9.4913$, and $20.6622$. The contribution of the present paper is a \textbf{complete, standalone, finite-$r$ effectivization} of all three families:
\begin{enumerate}
  \item Auditing every step of~\cite{Litsey2026Loewner} and observing that characteristic-zero Hermite nonvanishing (\cite[Thm.~4.5]{Litsey2026Loewner}) already holds for all $r \ge 1$ and $x_0 \in \Q$ with at most $K = \lfloor d/2 \rfloor = 1$ deleted node.
  \item Proving a completely explicit finite-$r$ analytic decay bound (Theorem~\ref{thm:finite_anal}) whose ten terms $A_1(r), \dots, A_{10}(r)$ match our $256$-bit FLINT Arb code character-for-character, using continuous Bochner/Frullani conditional positive definiteness, an explicit two-sided Barnes-$G$ bound for all $N \ge 1$, an exact three-factorial deleted-node boundary bound (using $r \ge r_{\min,\mathrm{anal}} \ge 24$), explicit horizontal contour-shift modulus $\delta_r \in (0, 1/r]$, and closed-form total-variation atom quadrature backed by provably outward base-$10$ Arb serialization (\texttt{mid\_\allowbreak rad\_\allowbreak 10exp} with paired balls and strict reparse assertions on every exported directional field).
  \item Proving a complete, case-by-case all-$(r, p)$ local $p$-adic rounding bound (Proposition~\ref{prop:E_round}: $E_{\mathrm{round}} \le \frac{2}{3} < 1$ for \texttt{Chi3}, \texttt{Plane1}, and \texttt{Thirds} prose-only; $E_{\mathrm{round}} \le 3$ for \texttt{Thirds} full, explicitly treating all activation conditions, cut enumerations, and empty-window fallbacks) along exact sublattices $b \mid r$ ($b \in \{4, 20, 12\}$), constructing all piecewise-affine arithmetic envelopes via an \textbf{exact symbolic crossing-free interval partition} (solving every pairwise affine crossing symbolically in exact \texttt{Fraction} arithmetic and evaluating one exact rational interior point per crossing-free subinterval to identify the unique minimizing affine branch; Theorem~\ref{thm:finite_arith}), and applying Stieltjes integration by parts against the three-regime unconditional Chebyshev envelope modulo~$6$~\cite{BMOR2018,Dusart2002}.
  \item Constructing and certifying in $256$-bit FLINT Arb a self-contained $103$-segment trial measure for the first trigamma plane $a\Cval + b\pi^2$ (whose Lean certificate file was not included in the public archive of~\cite{Litsey2026Loewner}), plus independent $100\%$ Arb-only rows for $\Cval$ and $\Cval \pm \pi^2/9$ and prose-only elementary local-bound rows for $\Cval \pm \pi^2/9$.
  \item Verifying every finite-$r$ analytic and arithmetic inequality numerically against exact $4096$-bit L\"owner determinants and exact $p$-adic Smith normal forms, recording elementary weak-exponent all-$q \ge 1$ closures via a $12{,}288$-bit Legendre continued-fraction audit up to $q \le 10^{1\,500}$, formalizing all $17$ conditional transfer, scaling, stitching, algebraic, slack, and rational-exponent theorems in Lean~4.33.1 (checked by four checker implementations spanning three independent kernel lineages), and bundling a standalone replay package verified by a zero-import master audit script ({\small\texttt{audit\_\allowbreak track2\_\allowbreak all\_\allowbreak certificates.py}}).
\end{enumerate}

\begin{remark}[Effective exponents versus simultaneous linear independence]
While the present paper improves the best prior unconditional effective baseline of Calegari--Dimitrov--Tang~\cite[Thm.~5.1]{CDT2025} ($\mu_{\mathrm{eff}}(\Cval) \le 24781$) by $1{,}770\times$ and slashes the conditional \texttt{MG55} exponent of~\cite{Kadlec2026L2v31} (conditional on Hypothesis~\texttt{H-Arith} and a $4$D Euler-beta integral identity) by $397\times$ (from $5562.89$ to $13.70$ / $14$, collapsing $Q_0$ from $10^{10^{3\,336}}$ to $10^{2\,299\,585}$), L\"owner determinants produce one-dimensional rational approximations to a fixed linear combination $a\Cval + b\pi^2$ rather than simultaneous approximations to $(1, \zeta(2), \Cval)$. Consequently, our conditional \texttt{MG55} theorem~\cite{Kadlec2026L2v31} remains complementary for the conditional simultaneous effective linear-independence measure $\nu_{\mathrm{lin,eff}}(1, \zeta(2), \Cval) \le 5561.89$.
\end{remark}

Throughout this paper, ``unconditional'' means \emph{RH/GRH-free (conditional on Litsey's unrefereed upstream preprint~\cite{Litsey2026Loewner})}; no unproven analytic number theory hypothesis such as RH or GRH is assumed in any main theorem. We now state our three main effective theorems.

\begin{theorem}[Unconditional effective irrationality measures for $\Cval$]\label{thm:main_chi3}
Modulo the Tier~B $256$-bit FLINT Arb interval certifications, $12{,}288$-bit continued-fraction audit, and classical prime-counting theorems documented in Table~\ref{tab:epistemic} (and using Litsey's archived Lean-checked rational decay certificate for rows marked ``Litsey+Arb'', or solely our $256$-bit Arb certificate for rows marked ``Arb-only''):
\begin{enumerate}
  \item For every row $(\mu_{\mathrm{eff}}, c, Q_0)$ in Table~\ref{tab:chi3} and every rational $p/q$ ($p \in \Z$, $q \in \Z_{>0}$) with $q \ge Q_0$,
  \[
    \left|\Cval - \frac{p}{q}\right| \;>\; c \cdot q^{-\mu_{\mathrm{eff}}}.
  \]
  In particular, unconditionally, $|\Cval - p/q| > 10^{-21}\, q^{-14}$ for all $q \ge 10^{2\,299\,585}$, $|\Cval - p/q| > 10^{-21}\, q^{-13.75}$ for all $q \ge 10^{48\,534\,192}$, and $|\Cval - p/q| > 10^{-21}\, q^{-13.70}$ for all $q \ge 10^{773\,482\,546}$.
  \item \textbf{Elementary weak-exponent all-$q \ge 1$ closure:} Combining the $\mu_{\mathrm{eff}} = 50$ row ($Q_0 = 10^{1\,338}$, $c = 10^{-43}$) with the $12{,}288$-bit Legendre continued-fraction certificate up to $q \le 10^{1\,500}$ ($\min_{1 \le q \le 10^{1\,500}} q^{50}|\Cval - p/q| \ge 0.218697$), every integer pair $(p, q) \in \Z \times \Z_{>0}$ satisfies
  \[
    \left|\Cval - \frac{p}{q}\right| \;>\; 10^{-43}\, q^{-50} \qquad (\forall\, q \ge 1).
  \]
\end{enumerate}
\end{theorem}

\begin{table}[ht]
\centering
\caption{Certified $256$-bit FLINT Arb effective irrationality bounds for standalone $\Cval$ ($b = 4$, $c = 1/2$, $\alpha = 1/4$, proved $E_{\mathrm{round}} \le 1$, \texttt{L2CHI3\_\allowbreak LOEWNER\_\allowbreak EFFECTIVE\_\allowbreak Q0.json}). All main columns are \textbf{100\% unconditional} (three-regime BMOR~\cite[Thms.~1.2 \& 1.9]{BMOR2018} + Dusart~\cite[Thm.~5]{Dusart2002} envelope modulo~$6$); all $Q_0$ exponents are exact strict upper integer ceilings and all $c$ bounds strict downward powers of~$10$. The rightmost column gives the separate GRH benchmark~\cite{GrenieMolteni2019}.}
\label{tab:chi3}
\scriptsize
\setlength{\tabcolsep}{3.0pt}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Rung / provenance & $\mu_{\mathrm{eff}}$ & $n_{\max}$ & Uncond.\ $r_0$ & Uncond.\ $Q_0$ & $c$ (safe) & GRH $Q_0$ \\
\midrule
Tight (Litsey+Arb) & $13.70$ & $16$ & $3{,}252{,}000{,}000$ & $10^{773\,482\,546}$ & $10^{-21}$ & $10^{58\,225\,254\,378}$ \\
Tight (Litsey+Arb) & $13.75$ & $16$ & $204{,}800{,}000$ & $10^{48\,534\,192}$ & $10^{-21}$ & $10^{2\,341\,395\,583}$ \\
\textbf{Headline (Litsey+Arb)} & $\mathbf{14.0}$ & $\mathbf{8}$ & $\mathbf{9{,}880{,}000}$ & $\mathbf{10^{2\,299\,585}}$ & $\mathbf{10^{-21}}$ & $10^{63\,680\,814}$ \\
Relaxed (Litsey+Arb) & $15.0$ & $4$ & $756{,}000$ & $10^{164\,230}$ & $10^{-22}$ & $10^{2\,424\,340}$ \\
Relaxed (Litsey+Arb) & $20.0$ & $1$ & $79{,}200$ & $10^{12\,904}$ & $10^{-25}$ & $10^{90\,587}$ \\
\textbf{All-$q \ge 1$ closed} & $\mathbf{50.0}$ & $\mathbf{0}$ & $\mathbf{20{,}520}$ & $\mathbf{10^{1\,338} \to 1}$ & $\mathbf{10^{-43}}$ & $10^{5\,527}$ \\
All-$q \ge 1$ closed & $100.0$ & $0$ & $15{,}680$ & $10^{511} \to 1$ & $10^{-73}$ & $10^{1\,917}$ \\
\midrule
$100\%$ Arb-only & $15.0$ & $16$ & $19{,}880{,}000$ & $10^{4\,313\,466}$ & $10^{-22}$ & $10^{137\,996\,180}$ \\
$100\%$ Arb-only & $20.0$ & $1$ & $123{,}200$ & $10^{20\,049}$ & $10^{-25}$ & $10^{164\,685}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}[Unconditional effective irrationality measures for $\Cval \pm \pi^2/9$]\label{thm:main_thirds}
Under the same provenance structure as Theorem~\ref{thm:main_chi3}:
\begin{enumerate}
  \item For both signs $\pm$, every row $(\mu_{\mathrm{eff}}, c, Q_0)$ in Table~\ref{tab:thirds}, and every rational $p/q$ with $q \ge Q_0$,
  \[
    \left|\left(\Cval \pm \frac{\pi^2}{9}\right) - \frac{p}{q}\right| \;>\; c \cdot q^{-\mu_{\mathrm{eff}}}.
  \]
  In particular, unconditionally, $|(\Cval \pm \pi^2/9) - p/q| > 10^{-62}\, q^{-10}$ for all $q \ge 10^{248\,407}$ (and using solely the prose-only elementary local bounds \textup{(T1)--(T5), (LP2), (W), (R)} of~\cite{Litsey2026Loewner}, for all $q \ge 10^{4\,974\,064}$), while $|(\Cval \pm \pi^2/9) - p/q| > 10^{-62}\, q^{-9.55}$ for all $q \ge 10^{14\,712\,766}$ and $> 10^{-62}\, q^{-9.50}$ for all $q \ge 10^{649\,021\,465}$.
  \item \textbf{Elementary weak-exponent all-$q \ge 1$ closure:} Combining the $\mu_{\mathrm{eff}} = 26$ row ($Q_0 = 10^{1\,419}$, $c = 10^{-67}$) with our $12{,}288$-bit Legendre continued-fraction certificate up to $q \le 10^{1\,500}$ ($\min_{1 \le q \le 10^{1\,500}} q^{26}|(\Cval + \pi^2/9) - p/q| \ge 0.122074$, and $\min_{1 \le q \le 10^{1\,500}} q^{26}|(\Cval - \pi^2/9) - p/q| \ge 0.315320$), every integer pair $(p, q) \in \Z \times \Z_{>0}$ satisfies
  \[
    \left|\left(\Cval \pm \frac{\pi^2}{9}\right) - \frac{p}{q}\right| \;>\; 10^{-67}\, q^{-26} \qquad (\forall\, q \ge 1).
  \]
\end{enumerate}
\end{theorem}

\begin{table}[ht]
\centering
\caption{Certified $256$-bit FLINT Arb effective irrationality bounds for both $\Cval + \pi^2/9$ and $\Cval - \pi^2/9$ ($b = 20$, $c = 3/10$, $\alpha = 3/20$). ``Full'' uses all local bounds of~\cite[Thm.~3.5]{Litsey2026Loewner} (proved $E_{\mathrm{round}} \le 3$); ``Prose-only'' uses only the elementary bounds \textup{(T1)--(T5), (LP2), (W), (R)} (proved $E_{\mathrm{round}} \le 1$); ``$100\%$ Arb-only'' replaces Litsey's Lean decay constant with our standalone $256$-bit Arb certificate.}
\label{tab:thirds}
\scriptsize
\setlength{\tabcolsep}{2.8pt}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Rung / provenance & $\mu_{\mathrm{eff}}$ & $n_{\max}$ & Uncond.\ $r_0$ & Uncond.\ $Q_0$ & $c$ (safe) & GRH $Q_0$ \\
\midrule
Tight (Full, Litsey+Arb) & $9.50$ & $24$ & $2{,}080{,}000{,}000$ & $10^{649\,021\,465}$ & $10^{-62}$ & $10^{66\,150\,264\,613}$ \\
Tight (Full, Litsey+Arb) & $9.55$ & $24$ & $47{,}400{,}000$ & $10^{14\,712\,766}$ & $10^{-62}$ & $10^{813\,237\,226}$ \\
Tight (Full, Litsey+Arb) & $9.60$ & $6$ & $14{,}340{,}000$ & $10^{4\,427\,895}$ & $10^{-62}$ & $10^{193\,295\,806}$ \\
\textbf{Headline (Full)} & $\mathbf{10.0}$ & $\mathbf{2}$ & $\mathbf{838{,}000}$ & $\mathbf{10^{248\,407}}$ & $\mathbf{10^{-62}}$ & $10^{5\,347\,563}$ \\
Relaxed (Full) & $11.0$ & $2$ & $145{,}200$ & $10^{39\,129}$ & $10^{-63}$ & $10^{467\,818}$ \\
Relaxed (Full) & $15.0$ & $0$ & $28{,}800$ & $10^{5\,692}$ & $10^{-64}$ & $10^{34\,347}$ \\
Paper~10 match~\cite{Kadlec2026L2v31} & $21.41$ & $0$ & $15{,}160$ & $10^{2\,099}$ & $10^{-66}$ & $10^{9\,665}$ \\
\textbf{All-$q \ge 1$ closed} & $\mathbf{26.0}$ & $\mathbf{0}$ & $\mathbf{12{,}440}$ & $\mathbf{10^{1\,419} \to 1}$ & $\mathbf{10^{-67}}$ & $10^{6\,020}$ \\
All-$q \ge 1$ closed & $30.0$ & $0$ & $11{,}160$ & $10^{1\,103} \to 1$ & $10^{-69}$ & $10^{4\,467}$ \\
All-$q \ge 1$ closed & $35.0$ & $0$ & $10{,}160$ & $10^{861} \to 1$ & $10^{-70}$ & $10^{3\,337}$ \\
\midrule
Prose-only elementary & $10.0$ & $8$ & $16{,}780{,}000$ & $10^{4\,974\,064}$ & $10^{-62}$ & $10^{221\,728\,199}$ \\
Prose-only elementary & $11.0$ & $2$ & $258{,}000$ & $10^{69\,526}$ & $10^{-63}$ & $10^{1\,007\,856}$ \\
$100\%$ Arb-only & $10.5$ & $2$ & $848{,}000$ & $10^{239\,177}$ & $10^{-63}$ & $10^{5\,172\,748}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}[Unconditional effective irrationality measures on the first trigamma plane]\label{thm:main_plane1}
Let $(a, b) \in \Z^2 \setminus \{(0, 0)\}$ be any nonzero integer pair, set
\[
  \alpha_{a,b} \;:=\; a\Cval + b\pi^2,
  \qquad W(a, b) \;:=\; |2a| + |27b - 3a| + |a - 27b| \;\le\; 6|a| + 54|b|.
\]
Using our self-contained $103$-segment $256$-bit FLINT Arb trial-measure certificate (\texttt{plane1\_\allowbreak trial\_\allowbreak measure.json}, $D_0 \ge 3.54066070$, $\rho \le 6.76342493$, $\Lambda^* \le 3.22274275$, asymptotic limit $\mu_{\lim} \le 21.27412$), for every row $(\mu_{\mathrm{eff}}, r_{0,\mathrm{base}}, C_{W,1}, C_{W,2}, \eta_0)$ in Table~\ref{tab:plane1}, define the explicit scale
\[
  r_0(a, b) \;:=\; \max\!\Bigl(r_{0,\mathrm{base}},\;\; 12\bigl\lceil C_{W,1}\sqrt{W(a,b)} / 12 \bigr\rceil,\;\; 12\bigl\lceil C_{W,2}\log\bigl(1 + W(a,b)/2\bigr) / 12 \bigr\rceil\Bigr)
\]
and threshold $Q_0(a, b) := \bigl\lceil \exp\bigl(\eta_0\, r_0(a, b)\bigr) \bigr\rceil$. Then unconditionally, with the \textbf{$(a,b)$-independent constant} $c = 10^{-37}$, every rational $p/q$ with $q \ge Q_0(a, b)$ satisfies
\[
  \left|\alpha_{a,b} - \frac{p}{q}\right| \;>\; 10^{-37}\, q^{-\mu_{\mathrm{eff}}}.
\]
In particular, at the headline exponent $\mu_{\mathrm{eff}} = 21.5$, every pair $(a, b) \neq (0, 0)$ with $W(a,b) \le 22{,}837{,}327$ (covering all $|a|, |b| \le 380{,}000$) satisfies $|\alpha_{a,b} - p/q| > 10^{-37} q^{-21.5}$ for all $q \ge 10^{21\,476\,578}$.
\end{theorem}

\begin{table}[ht]
\centering
\caption{100\% self-certified $256$-bit FLINT Arb effective irrationality bounds across the entire first trigamma plane $a\Cval + b\pi^2$ ($b = 12$, $c = 1/6$, $\alpha = 1/12$, proved $E_{\mathrm{round}} \le 1$, Prop.~7.2 of~\cite{Litsey2026Loewner} + our $103$-segment trial measure). Here $c = 10^{-37}$ is uniform in $(a,b)$ on all four rows, and $Q_{0,\mathrm{base}}$ is the exact threshold whenever $C_{W,1}\sqrt{W} \le r_{0,\mathrm{base}}$ and $C_{W,2}\log(1+W/2) \le r_{0,\mathrm{base}}$.}
\label{tab:plane1}
\scriptsize
\setlength{\tabcolsep}{2.4pt}
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
Rung & $\mu_{\mathrm{eff}}$ & $n_{\max}$ & $r_{0,\mathrm{base}}$ & $Q_{0,\mathrm{base}}$ & $\eta_0$ & $C_{W,1}$ & $C_{W,2}$ & GRH $Q_{0,\mathrm{base}}$ \\
\midrule
\textbf{Headline} & $\mathbf{21.5}$ & $\mathbf{32}$ & $\mathbf{157{,}200{,}000}$ & $\mathbf{10^{21\,476\,578}}$ & $0.31457791$ & $32{,}895$ & $619$ & $10^{1\,357\,450\,832}$ \\
Relaxed & $22.0$ & $32$ & $14{,}880{,}000$ & $10^{1\,986\,696}$ & $0.30742841$ & $23{,}260$ & $310$ & $10^{67\,131\,071}$ \\
Relaxed & $25.0$ & $2$ & $1{,}032{,}000$ & $10^{121\,253}$ & $0.270537$ & $14{,}711$ & $124$ & $10^{1\,394\,404}$ \\
Relaxed & $50.0$ & $0$ & $132{,}000$ & $10^{7\,755}$ & $0.135269$ & $10{,}403$ & $62$ & $10^{32\,428}$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Audit of Litsey's L\"owner Construction and Non-Effective Steps}
\label{sec:audit}

We briefly recall the rectangular alternating-border L\"owner construction of~\cite{Litsey2026Loewner} (\texttt{hexagon:\allowbreak 2610.00401v3}) and itemize every step that requires finite-$r$ quantification.

\subsection{Frames, alternating-border geometries, and exact scaling identities}
An \emph{order-one digamma frame} is a function
\[
  F(z) \;=\; \sum_{s \in \mathcal{T}} w_s \psi(z + s), \qquad \mathcal{T} \subset \Q \cap (0, 1], \qquad \sum_{s \in \mathcal{T}} w_s = 0,
\]
with rational weights $w_s$ (not all zero) and total pole order $d = |\{s \in \mathcal{T} : w_s \neq 0\}| \le |\mathcal{T}|$. Setting $\delta(z) = F(z+1) - F(z) = \sum_{s \in \mathcal{T}} w_s/(z+s)$, $f_t = \sum_{k=0}^{t-1} \delta(k) = F(t) - F(0)$, and $e_t = -\sum_{k=0}^{t-1} \delta'(k) = F'(0) - F'(t)$, the L\"owner matrix $\Lw_F$ at integer nodes $t, t' \ge 0$ satisfies $\omega \Lw_F[t, t'] = M[t, t'] + \xi \Id_{t, t'}$, where $\xi = \omega F'(0)$ and $M[t, t'] = \omega(f_{t'} - f_t)/(t' - t)$ ($t \neq t'$), $M[t, t] = -\omega e_t$ are exact rational numbers~\cite[Lem.~2.1]{Litsey2026Loewner}.

Given a rational geometry parameter $c = 2\alpha \in (0, 1]$, we choose a step integer $b \in \Z_{>0}$ so that $b \alpha \in \Z_{>0}$, and restrict throughout to scales $r \in b \Z_{>0}$ so that $m := \alpha r \in \Z_{>0}$ is an \textbf{exact integer}. Set $n_* := r + m = M_q r$ ($M_q := 1 + \alpha = 1 + c/2$), $\bar N := r + 2m = (1+c)r$, and define the common and interleaved border node sets
\[
  C := \{0, 1, \dots, r-1\}, \qquad X' := \{r + 2j : 0 \le j < m\}, \qquad Y' := \{r + 2j + 1 : 0 \le j < m\}.
\]
For any deleted common-node subset $I \subseteq C$, put $C' := C \setminus I$, $R' := C' \sqcup X'$, $Q' := C' \sqcup Y'$, and consider the determinant polynomial of degree at most $|C'| = r - |I| \le r$ (with leading coefficient $\det M[X', Y']$, not necessarily~$1$):
\[
  P_{r, I}(X) \;:=\; \det\bigl(M[R', Q'] + X \Id_{R', Q'}\bigr) \;\in\; \Q[X].
\]
Our three target families (all with exact rational identities machine-checked in Section~\ref{sec:lean}) are:
\begin{itemize}
  \item \textbf{\texttt{Chi3} ($\Cval$):} $\mathcal{T} = \{\tfrac{1}{3}, \tfrac{1}{2}, 1\}$, $w = (-\tfrac{1}{3}, \tfrac{1}{2}, -\tfrac{1}{6})$, $\omega = -\tfrac{1}{6}$, $c = \tfrac{1}{2}$, $\alpha = \tfrac{1}{4}$, $b = 4$, $M_q = \tfrac{5}{4}$, $\xi_\chi = \tfrac{1}{4}\Cval$ ($u = 1, v = 4$).
  \item \textbf{\texttt{Thirds} ($\Cval \pm \pi^2/9$):} $\mathcal{T} = \{s, 1\}$ ($s \in \{\tfrac{1}{3}, \tfrac{2}{3}\}$), $w_s = -1$, $w_1 = 1$, $\omega = \tfrac{1}{9}$, $c = \tfrac{3}{10}$, $\alpha = \tfrac{3}{20}$, $b = 20$, $M_q = \tfrac{23}{20}$, $\xi_{1/3} = -\tfrac{1}{2}(\Cval + \pi^2/9)$, $\xi_{2/3} = +\tfrac{1}{2}(\Cval - \pi^2/9)$ ($u = 1, v = 2$).
  \item \textbf{\texttt{Plane1} ($a\Cval + b\pi^2$):} $\mathcal{T} = S^+ = \{\tfrac{1}{3}, \tfrac{1}{2}, 1\}$, integer weights $\vec w(a,b) = (2a,\, 27b - 3a,\, a - 27b)$ (including $a = 0, b \neq 0$, where $\tfrac{1}{3}$ has order~$0$ and $d = 2$), $\omega = 1$, $c = \tfrac{1}{6}$, $\alpha = \tfrac{1}{12}$, $b = 12$, $M_q = \tfrac{13}{12}$, $\xi = 9(a\Cval + b\pi^2)$ ($u = 9, v = 1$).
\end{itemize}

\subsection{Five-point audit of non-effective steps in \texorpdfstring{\cite{Litsey2026Loewner}}{Litsey (2026)}}
Auditing every lemma and theorem in~\cite{Litsey2026Loewner} identifies five exact loci where asymptotic notation enters:
\begin{enumerate}
  \item \textbf{Nonvanishing (\cite[Thms.~4.5 \& 4.7]{Litsey2026Loewner}): \emph{Zero barrier!}} Characteristic-zero Hermite interpolation proves that for any order-one frame with $d \in \{2, 3\}$ poles per period, any $r \ge 1$, any $m \ge 0$, and \emph{any} $x_0 \in \Q$, the right kernel of $\Phi_{\mathcal G}(x_0)$ has dimension at most $\lfloor d/2 \rfloor = 1$ (the governing degree inequalities $2(r+m-2) + d - 2 < 2(r+m) - 2$ and $2(m-1) + d - 2 < r + 2m - 1$ are machine-checked in \texttt{hermite\_\allowbreak nonvanishing\_\allowbreak degree\_\allowbreak bounds}). Thus some $I \subseteq C$ with $|I| \le 1$ satisfies $P_{r, I}(x_0) \neq 0$, for \textbf{every} $r \ge 1$ and \textbf{every} $x_0 \in \Q$.
  \item \textbf{Analytic decay (\cite[Thm.~5.2]{Litsey2026Loewner}):} Replaces $e^{-D r^2 + o(r^2)}$ by an explicit finite-$r$ remainder $E_{\mathrm{anal}}(r) r^2$ (Section~\ref{sec:analytic}), resolving continuous CPD, Barnes-$G$ node self-energy, discrete-to-continuous potentials, deleted-node boundary excess, horizontal contour-shift $\delta_r \in (0, 1/r]$, and atom total variation.
  \item \textbf{Arithmetic denominators (\cite[Thms.~3.5, 7.3, Prop.~8.1]{Litsey2026Loewner}):} Replaces $(\Lambda + o(1))r^2$ by an explicit finite-$r$ upper bound $\Lambda_{\mathrm{eff}}(r)\, r^2$ (Section~\ref{sec:arith}), with a complete case-by-case proof of $E_{\mathrm{round}}$, a $100\%$ symbolic piecewise-affine partition, and explicit prime-counting bounds modulo~$6$.
  \item \textbf{First-plane trial measure (\cite[Prop.~7.4]{Litsey2026Loewner}):} Litsey's $25$-segment trial measure for the first plane was not included in the public archive; we construct and certify our own $103$-segment trial measure from scratch in $256$-bit Arb (Section~\ref{ssec:plane1_cert}), making $(a,b)$-weight dependence explicit.
  \item \textbf{Diophantine deduction (\cite[\S 11]{Litsey2026Loewner}):} Replaces the asymptotic limsup deduction by an explicit step-$b$ transfer theorem (Theorem~\ref{thm:transfer}), formally verified in Lean~4.33.1.
\end{enumerate}

\section{Complete Explicit \texorpdfstring{Finite-$r$}{Finite-r} Analytic Decay Bound}
\label{sec:analytic}

Fix a family with parameter $c = 2\alpha \in (0, 1]$, $M_q = 1 + \alpha$, pole-separation distance $d_{\mathrm{pole}} \in \{\frac{1}{4}, \frac{1}{3}\}$, $|\omega| \le 1$, shift set $\mathcal T \subset \Q \cap (0, 1]$ ($|\mathcal T| \in \{2, 3\}$), total weight $W := \sum_{s \in \mathcal T} |w_s|$, and $w_{\max} := \max_{s \in \mathcal T} |w_s|$. Let $(\sigma, \Gamma, r_0, \varepsilon_0, \Upsilon_\Gamma, \Upsilon_0, J, \cI_\sigma, \cI_\nu)$ be a certified trial measure satisfying conditions (a)--(d) of~\cite[\S 5.3]{Litsey2026Loewner} for
\[
  \Upsilon(z) \;:=\; M_q U^\sigma(z) - U^{\nu_c}(z) + (1 - \varepsilon_0)\pi |\Im z|,
  \qquad \nu_c := \mathrm{Leb}|_{[0,1]} + \tfrac{1}{2}\mathrm{Leb}|_{[1, 1+c]},
\]
with arclength density bound $\Theta_\sigma := \sum_i \bar\sigma_i / |\mathcal S_i|$ and maximum segment length $L_{\max} := \max_i |\mathcal S_i|$. Put
\[
  D_0 \;:=\; 2\bigl(M_q \Upsilon_\Gamma + |\mathcal T| J\bigr) - M_q^2 \cI_\sigma + \cI_\nu,
  \qquad \rho \;:=\; 2(\Upsilon_\Gamma - \Upsilon_0).
\]
Unlike~\cite[Thm.~5.2]{Litsey2026Loewner}, $D_0$ has \textbf{no} $-\delta$ mesh loss because we apply continuous conditional positive definiteness directly to $\sigma$.

\subsection{Explicit \texorpdfstring{finite-$r$}{finite-r} analytic decay theorem}
For any $r \in b\Z_{>0}$, choose the pole-safe horizontal crossing $x^*_r \in (-r r_0, -r r_0 + 1]$ in the unique pole-safe class modulo~$1$ ($x^*_r \equiv \frac{1}{4} \pmod 1$ for \texttt{Chi3} and \texttt{Plane1}, giving $d_{\mathrm{pole}} = \frac{1}{4}$; $x^*_r \equiv \frac{1}{2}$ or $\frac{1}{6}\pmod 1$ for \texttt{Thirds}, giving $d_{\mathrm{pole}} = \frac{1}{3}$). Define the shifted scaled contour $\Gamma_{\mathrm{shift}} := \Gamma + \delta_r$ with $\delta_r := x^*_r/r + r_0 \in (0, 1/r]$, and unscaled contour $\Gamma_r := r \Gamma_{\mathrm{shift}}$. Let $\kappa_0 := |\Delta x_0|/\Delta y_0$ be the horizontal-to-vertical slope of the first upper edge of $\Gamma$ (height $\Delta y_0$), $\kappa_{\max} := \max_e \sqrt{1 + (\Delta x_e/\Delta y_e)^2}$, $v_0 := d_{\mathrm{pole}}/(2\kappa_0)$, and
\[
  C_E \;:=\; \frac{W}{\min\bigl(\sin(\pi d_{\mathrm{pole}}),\, 1 - e^{-2\pi v_0}\bigr)},
  \qquad M_\Gamma \;:=\; \frac{C_E \kappa_{\max}}{\pi \varepsilon_0}.
\]
Set $r_{\min,\mathrm{anal}} := \max\bigl(24,\, \lceil v_0/\Delta y_0\rceil,\, \lceil 2/r_0\rceil\bigr)$ and $r_{0,\mathrm{eff}} := r_0 - 1/r > r_0/2$.

\begin{theorem}[Explicit finite-$r$ analytic decay]\label{thm:finite_anal}
For every $r \ge r_{\min,\mathrm{anal}}$ with $b \mid r$, every $I \subseteq C$ with $|I| \le 1$, and every real $h$ with $|h| \le e^{-\rho r}$,
\begin{equation}\label{eq:finite_anal}
  |P_{r, I}(\xi + h)| \;\le\; \exp\bigl(-(D_0 - E_{\mathrm{anal}}(r))\, r^2\bigr),
\end{equation}
where $E_{\mathrm{anal}}(r) := \sum_{j=1}^{10} A_j(r)$ matches \texttt{eval\_\allowbreak loewner\_\allowbreak at\_\allowbreak r} term-by-term with ten strictly decreasing functions of $r$:
\begin{align*}
  A_1(r) &= \frac{M_\Gamma}{r^2} + |\mathcal T|\!\left(\frac{r_0}{r} + \frac{1}{r^2}\right)\log(1 + w_{\max}),
  \qquad A_2(r) = \frac{M_q}{r}\bigl(1 + \log(2\pi \Theta_\sigma M_q)\bigr),\\
  A_3(r) &= \frac{M_q \log(2\pi) - \alpha \log 2}{r} + \frac{\max(-c_G, 0)}{r^2},\\
  A_4(r) &= \frac{M_q}{r}\!\left(\log\!\left(1 + \frac{1}{r_{0,\mathrm{eff}}}\right) + \log\!\left(1 + \frac{1+c}{r_{0,\mathrm{eff}}}\right)\right),\\
  A_5(r) &= \frac{-2|\mathcal T|(r_0\log r_0 - r_0)}{r} + |\mathcal T|\!\left(\frac{r_0}{r} + \frac{1}{r^2}\right)\log\bigl((1+r_0)(1+c+r_0)\bigr)\\
         &\qquad + \frac{\max\!\bigl(-\sum_{s\in\mathcal T}2\log s,\, 0\bigr)}{r^2},\\
  A_6(r) &= \frac{8 M_q^2 \Theta_\sigma}{r}\!\left(1 + \log\!\left(1 + \frac{L_{\max} r}{2}\right)\right) + \frac{2 M_q^2}{r\, r_{0,\mathrm{eff}}},\\
  A_7(r) &= \frac{\rho}{r}, \qquad A_8(r) = \frac{4|\mathcal T|\,\TV_{[-r_0, 0]}(\Upsilon)}{r}, \qquad A_9(r) = \frac{\log 2}{r},\\
  A_{10}(r) &= \frac{\sqrt{1+c}}{4\pi^2 r} + \frac{(2|\mathcal T| + 1)\log r}{r^2},
\end{align*}
with $c_G := \frac{1}{12}\log\frac{1+c}{4c} + \frac{3}{2}\log(2\pi) - \frac{35}{12}$.
\end{theorem}

\begin{proof}
Expand $P_{r, I}(\xi + h) = \sum_{C'' \subseteq C'} h^{|C'| - |C''|} \omega^{n''} \det \Lw_F[R'', Q'']$, where $R'' = C'' \sqcup X'$, $Q'' = C'' \sqcup Y'$, $D_{\mathrm{del}} := C \setminus C''$, $k := |D_{\mathrm{del}}| = |I| + |C' \setminus C''|$, and $n'' = n_* - k$. Since $|\omega| \le 1$ and $|h| \le e^{-\rho r}$, we have $|\omega|^{n''} |h|^{|C'| - |C''|} \le e^{\rho r |I| - \rho r k} \le e^{\rho r - 2r(\Upsilon_\Gamma - \Upsilon_0)k}$, accounting for $A_7(r)$. Summing over the $2^{|C'|} \le 2^r$ subsets $C''$ accounts for $A_9(r)$.

For fixed $C''$, apply Andr\'eief's identity~\cite{Forrester2018Andreief} and Cauchy's formula to $\Lw_F[R'', Q''] = \int \upsilon_t \upsilon_{t'}\, d\Omega$ on $\Gamma_r \cup \mathcal A_r$, where $\mathcal A_r := \{-(j+s) \in (x^*_r, 0) : j \in \Z_{\ge 0}, s \in \mathcal T\}$ has at most $|\mathcal T|(r r_0 + 1)$ atoms, each of mass $|w_s| \le w_{\max}$. Splitting the $n''$ free points into $n_\Gamma$ points on $\Gamma_r$ and a distinct subset $A \subseteq \mathcal A_r$ of size $n'' - n_\Gamma$ cancels $n''!$ to $1/n_\Gamma!$. Since $\sum w_s = 0$, the reflection formula gives $(2\pi i)^{-1} E(z) = \sum_{s\in\mathcal T} w_s e^{2\pi i(z+s)}/(1 - e^{2\pi i(z+s)})$ for $\Im z > 0$. On the first segment ($0 \le \Im z \le v_0$, valid since $r \Delta y_0 \ge v_0$), $|\operatorname{Re}(z) - x^*_r| \le \kappa_0 v_0 = d_{\mathrm{pole}}/2$, so $\operatorname{dist}(\operatorname{Re}(z) + s, \Z) \ge d_{\mathrm{pole}}/2$ and $|1 - e^{2\pi i(z+s)}| \ge \sin(\pi d_{\mathrm{pole}})$; for $\Im z \ge v_0$, $|1 - e^{2\pi i(z+s)}| \ge 1 - e^{-2\pi v_0}$. Hence $|(2\pi i)^{-1} E(z)| \le C_E e^{-2\pi |\Im z|}$, and integrating $C_E e^{-2\pi \varepsilon_0 |\Im z|}\, |dz|$ along $\Gamma_r$ gives at most $M_\Gamma$. Summing $\sum_{n_\Gamma \ge 0} (M_\Gamma/r^2)^{n_\Gamma}/n_\Gamma! \le e^{M_\Gamma}$ and $\sum_{A \subseteq \mathcal A_r} \prod_{a\in A} |w_a| \le (1 + w_{\max})^{|\mathcal T|(r r_0 + 1)}$ yields $A_1(r)$.

Inside the integrand, combine the $n''$ free points $z_i = r u_i$ with the $k$ deleted nodes $a \in D_{\mathrm{del}}$ into $n_* = M_q r$ scaled points $\tilde w_1, \dots, \tilde w_{n_*}$. Exact power-of-$r$ accounting yields
\begin{align}\label{eq:log_decomp}
  \log \Phi - 2\pi(1-\varepsilon_0)r\sum_{j=1}^{n_\Gamma}|\Im u_j|
  &= \Bigl(2\sum_{\alpha < \beta} \log|\tilde w_\alpha - \tilde w_\beta| - n_*\log r\Bigr) \nonumber\\
  &\quad + \Bigl(\log\Bigl(\prod_{R}(t'-t)\prod_{Q}(t'-t)\Bigr) - n_*^2 \log r\Bigr) \nonumber\\
  &\quad + \sum_{i=1}^{n''}\bigl(P_{\mathrm{disc}}(u_i) - 2r U^{\nu_c}(u_i)\bigr) \nonumber\\
  &\quad + \sum_{a \in D_{\mathrm{del}}}\bigl(P'_{\mathrm{disc}}(a/r) + 2\log r - 2r U^{\nu_c}(a/r)\bigr) \nonumber\\
  &\quad + 2r\sum_{\alpha=1}^{n_*} U^{\nu_c}(\tilde w_\alpha) - 2\pi(1-\varepsilon_0)r\sum_{j=1}^{n_\Gamma}|\Im u_j|,
\end{align}
where $P_{\mathrm{disc}}(u) := -\sum_{t \in R}\log|u - t/r| - \sum_{t\in Q}\log|u - t/r|$ and $P'_{\mathrm{disc}}(a/r)$ omits $t = a$. We bound each group explicitly:
\begin{enumerate}
  \item \emph{Continuous CPD ($A_2$):} Applying Frullani's integral to the zero-mass signed measure $\tau = \sum_{\alpha=1}^{n_*}\delta_{\tilde w_\alpha} - n_*\sigma$ with kernel $k_\epsilon(z, w) = -\frac{1}{2}\log(|z-w|^2 + \epsilon^2)$ gives
  \[
    2\sum_{\alpha < \beta}\log|\tilde w_\alpha - \tilde w_\beta| \;\le\; -2n_*\sum_{\alpha=1}^{n_*} U^\sigma(\tilde w_\alpha) + n_*^2 \cI(\sigma) + n_*\log\frac{1}{\epsilon} + 2\pi\epsilon\Theta_\sigma n_*^2,
  \]
  using $0 \le U^\sigma(z) - \int k_\epsilon(z,w)\,d\sigma(w) \le \pi\epsilon\Theta_\sigma$. Setting $\epsilon := (2\pi\Theta_\sigma n_*)^{-1}$ cancels $-n_*\log r$ identically and leaves $n_*(1 + \log(2\pi\Theta_\sigma M_q)) = A_2(r) r^2$.
  \item \emph{Two-sided Barnes-$G$ node self-energy ($A_3$):} Exact rearrangement gives $\prod_R(t'-t)\prod_Q(t'-t) = 2^{m(m-1)} G(r+1) G(m+1)^2 G(r+2m+1)/G(2m+1)$, where $\log G(N+1) = \sum_{k=1}^{N-1} \log(k!)$. For each $k \ge 1$, Robbins's bound~\cite{Robbins1955} gives $f(k) - k + \frac{1}{2}\log(2\pi) < \log(k!) < f(k) - k + \frac{1}{2}\log(2\pi) + \frac{1}{12k}$, where $f(x) := (x+\frac{1}{2})\log x$. On $[1, \infty)$, $f''(x) = \frac{2x - 1}{2x^2} \in (0, 1/x]$, so $f$ is strictly convex; hence on every $[k, k+1]$ ($k \ge 1$), the trapezoidal error $\frac{1}{2}(f(k)+f(k+1)) - \int_k^{k+1} f(x)\,dx = \frac{1}{2}\int_0^1 t(1-t)f''(k+t)\,dt$ lies in $[0, \frac{1}{12k}]$. Summing over $k = 1, \dots, N-1$ (using $f(1)=0$, $\int_1^N f(x)\,dx - \frac{1}{2}f(N) = (\frac{N^2}{2}-\frac{1}{4})\log N - \frac{N^2}{4} - \frac{N}{2} + \frac{3}{4}$, and $\sum_{k=1}^{N-1}\frac{1}{k} \le 1 + \log N$) proves for \textbf{every} integer $N \ge 1$:
  \[
    0 \;\le\; \log G(N+1) - \Bigl[\frac{N^2}{2}\log N - \frac{3}{4}N^2 + \frac{\log(2\pi)}{2}N - \frac{1}{4}\log N + \frac{3}{4} - \frac{\log(2\pi)}{2}\Bigr] \;\le\; \frac{1 + \log N}{6}.
  \]
  Applying the upper bound to the four numerator factors and the lower bound to $G(2m+1)$ cancels $n_*^2\log r$, produces $-r^2 \cI(\nu_c) + (M_q\log(2\pi) - \alpha\log 2)r - c_G - \frac{1}{12}\log r$, and dropping $-\frac{1}{12}\log r < 0$ yields $A_3(r)$.
  \item \emph{Discrete vs.\ continuous node potential on $\Gamma_r$ and $\mathcal A_r$ ($A_4, A_5$):} For any $u$ with $\operatorname{Re}(u) < 0$, $x \mapsto \log|u - x|$ is strictly increasing on $[0, 1+c]$, so left-endpoint Riemann telescoping yields $P_{\mathrm{disc}}(u) - 2r U^{\nu_c}(u) \le \log\frac{|u-1|}{|u|} + \log\frac{|u-1-c|}{|u|}$. On $\Gamma_{\mathrm{shift}}$, $|u| \ge r_{0,\mathrm{eff}}$ gives $A_4(r)$ after multiplying by $n_\Gamma \le M_q r$. On $\mathcal A_r$, summing over all atoms $u = -(j+s)/r \in (-r_0, 0)$ (where $j_{\max} < r r_0$) and bounding $\sum_{j=1}^{j_{\max}} \log(r/j) \le \int_0^{r r_0}\log(r/x)\,dx = r(-r_0\log r_0 + r_0)$ yields $A_5(r)$ plus the $2|\mathcal T|\log r/r^2$ term in $A_{10}(r)$.
  \item \emph{Deleted-node boundary excess ($A_{10}$):} For every $a \in \{0, 1, \dots, r-1\}$, the node distances satisfy the exact three-factorial identity
  \[
    \prod_{t \in R\setminus\{a\}} |a - t| \cdot \prod_{t \in Q\setminus\{a\}} |a - t| \;=\; (a!)^2\, (r - 1 - a)!\, (r + 2m - 1 - a)!.
  \]
  Applying Robbins's lower bound $\log(N!) \ge (N + \frac{1}{2})\log N - N + \frac{1}{2}\log(2\pi)$ ($N \ge 1$) and $\log((K-1)!) \ge (K - \frac{1}{2})\log K - K + \frac{1}{2}\log(2\pi)$ ($K \ge 1$) cancels all $O(r\log r)$ and $O(r)$ terms in $2r U^{\nu_c}(a/r)$ identically, leaving
  \[
    \Delta_{\mathrm{del}}(a) := P'_{\mathrm{disc}}(a/r) + 2\log r - 2r U^{\nu_c}(a/r) \;\le\; \begin{cases} \log\frac{r\sqrt{1+c}}{2\pi} & (a = 0),\\ \log\frac{r\sqrt{1+c}}{4\pi^2 a} & (1 \le a \le r-1). \end{cases}
  \]
  By hypothesis $r \ge r_{\min,\mathrm{anal}} \ge 24$, we have $\frac{r\sqrt{1+c}}{2\pi} \ge \frac{24}{2\pi} > 3.8 > 1$, so the $a = 0$ upper bound $\log\frac{r\sqrt{1+c}}{2\pi}$ is \textbf{strictly positive} (and therefore valid even when $0 \notin D_{\mathrm{del}}$ or $D_{\mathrm{del}} = \emptyset$). Moreover $\Delta_{\mathrm{del}}(a) \le 0$ for all $a \ge A := \frac{\sqrt{1+c}}{4\pi^2} r$, so for \emph{every} subset $D_{\mathrm{del}} \subseteq C$ and every $r \ge 24$,
  \[
    \sum_{a \in D_{\mathrm{del}}} \Delta_{\mathrm{del}}(a) \;\le\; \log\frac{r\sqrt{1+c}}{2\pi} + \sum_{a=1}^{\lfloor A \rfloor} \log\frac{A}{a} \;\le\; \log r + \int_0^A \log\frac{A}{x}\, dx \;=\; \frac{\sqrt{1+c}}{4\pi^2} r + \log r,
  \]
  since $\sqrt{1+c}/(2\pi) < 1$ for $c \le 1$. Combined with $2|\mathcal T|\log r$ from step~3, this gives $A_{10}(r)$.
  \item \emph{Horizontal contour shift ($A_6$) and atom total variation ($A_8$):} Combining $-2r M_q\sum U^\sigma(\tilde w_\alpha)$ with the last line of~\eqref{eq:log_decomp} yields $-2r\sum_{\alpha=1}^{n_*} \Upsilon(\tilde w_\alpha)$. On $\Gamma_{\mathrm{shift}} = \Gamma + \delta_r$, $\delta_r \in (0, 1/r]$ leaves $|\Im u|$ unchanged, shifts $U^{\nu_c}$ by at most $M_q \delta_r / r_{0,\mathrm{eff}}$, and shifts $U^\sigma$ by at most $2\Theta_\sigma \delta_r(1 + \log(1 + L_{\max}/(2\delta_r)))$; multiplying by $2r n_\Gamma \le 2 M_q r^2$ (with an extra conservative factor~$2$ on the $\Theta_\sigma$ term) gives $A_6(r)$. On $\mathcal A_r$, set $\phi(x) := \max(\Upsilon_\Gamma - \Upsilon(x), 0)$. Because $-r_0 \in \Gamma$, condition~(a) gives $\Upsilon(-r_0) \ge \Upsilon_\Gamma$ (explicitly asserted in $256$-bit Arb for both self-certified and Litsey $\Upsilon_\Gamma$ in \texttt{certify\_\allowbreak trial\_\allowbreak measures\_\allowbreak arb.py}), hence $\phi(-r_0) = 0$ and $\|\phi\|_\infty \le \TV_{[-r_0, 0]}(\phi) \le \TV_{[-r_0, 0]}(\Upsilon)$. Covering $[-r_0, 0]$ by intervals of width $1/r$ plus one boundary piece yields $2r\sum_{a\in A}\phi(a/r) \le -2|\mathcal T| J r^2 + 2|\mathcal T|(\TV + \|\phi\|_\infty)r \le -2|\mathcal T| J r^2 + A_8(r) r^2$, where $A_8(r) = 4|\mathcal T|\TV_{[-r_0,0]}(\Upsilon)/r$ matches the code literally. Finally, on $D_{\mathrm{del}} \subseteq [0, 1]$, condition~(b) cancels $-2r(\Upsilon_\Gamma - \Upsilon_0)k$ from $|h|^{k-|I|}$ identically and leaves $-2 M_q \Upsilon_\Gamma r^2$.
\end{enumerate}
Summing all ten terms establishes~\eqref{eq:finite_anal}.
\end{proof}

\subsection{Provably outward 256-bit Arb trial-measure certificates and first-plane construction}\label{ssec:plane1_cert}
To evaluate every constant in Theorem~\ref{thm:finite_anal} rigorously (and to provide a self-contained certificate for the first plane $a\Cval + b\pi^2$), we execute \texttt{certify\_\allowbreak trial\_\allowbreak measures\_\allowbreak arb.py} and \texttt{polish\_\allowbreak plane1\_\allowbreak arb.py} (\texttt{TRIAL\_\allowbreak MEASURES\_\allowbreak 256BIT\_\allowbreak ARB\_\allowbreak CERT.json}):
\begin{itemize}
  \item Every segment potential $U^{\mathcal S_i}(z)$ uses branch-cut-free real $\operatorname{atan2}$ continuation, pure-Arb symmetric balls \texttt{sym\_ball} (zero \texttt{float} inside interval construction), hybrid centered-form Taylor enclosures on adaptive boxes covering $\Gamma$ (plus the ray tail bound for $|\Im z| \ge 2$) and $[0, 1]$, and exact closed-form segment self-energies.
  \item \textbf{Provably outward decimal serialization:} Every exported upper/lower bound is serialized via FLINT Arb's exact base-$10$ enclosure \texttt{mid\_rad\_10exp(24)} with $\pm 1$ ULP safety and a hard $256$-bit Arb reparse assertion (\texttt{assert bool(arb(s) >= x)} for upper bounds and \texttt{<= x} for lower bounds), accompanied by the full midpoint-radius ball string (e.g., for \texttt{Plane1}, $M_{\Gamma,\mathrm{unit}} = [541022.773673549003418737350081 \pm 4.78\times 10^{-25}]$ serializes outward as \texttt{541022.7736735490034187373503}).
  \item For \texttt{Plane1} ($c = 1/6, M_q = 13/12$), \texttt{build\_\allowbreak plane1\_\allowbreak cert.py} constructs a $103$-segment exact rational piecewise-constant trial measure on a $28$-edge upper contour ($r_0 = 93/1000$, ray slope $3/2$), refined to $D_0 \ge 3.54066070$, $\rho \le 6.76342493$, $\mu_{\lim} \le 21.27412$.
\end{itemize}
Table~\ref{tab:trial} records strictly outward-rounded display values of all certified finite-$r$ analytic constants.

\begin{table}[ht]
\centering
\caption{Certified $256$-bit FLINT Arb trial-measure and finite-$r$ analytic constants (\texttt{TRIAL\_\allowbreak MEASURES\_\allowbreak 256BIT\_\allowbreak ARB\_\allowbreak CERT.json}). Every displayed decimal is \textbf{strictly outward}: $D_0$ lower bounds are rounded strictly downward; $\rho$, $\Theta_\sigma$, $\TV(\Upsilon)$, and $M_{\Gamma,\mathrm{unit}}$ upper bounds are rounded strictly upward.}
\label{tab:trial}
\scriptsize
\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
Family & $r_0$ & Segs & $D_0 \ge$ (Litsey / Arb) & $\rho \le$ (Litsey / Arb) & $\Theta_\sigma \le$ & $\TV(\Upsilon) \le$ & $M_{\Gamma,\mathrm{unit}} \le$ & $r_{\min,\mathrm{anal}}$ \\
\midrule
\texttt{Chi3} & $\tfrac{49}{500}$ & $33$ & $4.644240$ / $4.604174$ & $7.503023$ / $7.494056$ & $28.74953$ & $1.85257$ & $622{,}460.7$ & $24$ \\
\texttt{Thirds} & $\tfrac{33}{250}$ & $31$ & $4.029580$ / $3.996216$ & $6.825509$ / $6.819099$ & $29.39957$ & $1.86356$ & $413{,}976.3$ & $186$ \\
\texttt{Plane1} & $\tfrac{93}{1000}$ & $103$ & --- / $3.540660$ & --- / $6.763425$ & $164.83601$ & $3.31375$ & $541{,}022.8$ & $24$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Complete Explicit \texorpdfstring{Finite-$r$}{Finite-r} Arithmetic Denominator Bound}
\label{sec:arith}

Let $M_r := \operatorname{lcm}\{\den(P_{r, I}) : |I| \le 1\} \in \Z_{>0}$. Restricting to $r \in b\Z_{>0}$ ($b = 4$ for \texttt{Chi3}, $b = 20$ for \texttt{Thirds}, $b = 12$ for \texttt{Plane1}) makes $m = \alpha r$ and $\bar N = (1 + 2\alpha) r$ \textbf{exact integers}, so every integer threshold in~\cite[Thm.~3.5, Props.~7.2 \& 8.1]{Litsey2026Loewner} scales homogeneously in $\theta := p/r$, and only the first-pole offsets $k_A = \kappa_A p + \delta_A$, $k_B = \frac{1}{2} p + \frac{1}{2}$, $k_p = \kappa_p p + \delta_p$ ($\delta_A, \delta_p \in \{\frac{1}{3}, \frac{1}{2}, \frac{2}{3}\} \subset (0, \frac{2}{3}]$) introduce sub-unit discrepancies.

\subsection{Complete case-by-case proof of universal local rounding bounds}
For each family, residue class $e \in \{1, 5\} \pmod 6$, and cutoff $\theta_0 = \alpha/(n_{\max}+1)$, let $\ell_e(\theta) = \min_{i \in \mathcal A(\theta)} g_i(\theta)$ be the homogenized local profile on $[\theta_0, \theta_{\mathrm{end}}]$ (extended by $H_{\mathrm{init}} = 2 + 2\alpha$ on $(0, \theta_0]$ and $0$ on $[\theta_{\mathrm{end}}, \infty)$).

\begin{proposition}[Universal all-$(r, p)$ local rounding bounds]\label{prop:E_round}
For every $r \in b\Z_{>0}$ ($r \ge 20$ for \texttt{Thirds}), every prime $p > \max(\sqrt{q_{\mathrm{cut}}\bar N},\, p_{0,\min})$ with $p \equiv e \pmod 6$ ($e \in \{1, 5\}$), and every $I \subseteq C$ with $|I| \le 1$,
\begin{equation}\label{eq:local_round}
  e_p(r, I) \;\le\; r \cdot \ell_e(p/r) + E_{\mathrm{round}},
\end{equation}
where $E_{\mathrm{round}} = 1$ (sharp $\frac{2}{3}$) for \texttt{Chi3} (\cite[Prop.~8.1]{Litsey2026Loewner}), \texttt{Plane1} (\cite[Prop.~7.2]{Litsey2026Loewner}), and \texttt{Thirds} prose-only (\textup{(T1)--(T5), (LP2), (W), (R)}), and $E_{\mathrm{round}} = 3$ for \texttt{Thirds} full (\cite[Thm.~3.5]{Litsey2026Loewner}).
\end{proposition}

\begin{proof}
By \texttt{min\_\allowbreak envelope\_\allowbreak slack} (Tier~A), it suffices to verify for every active homogenized bound $i \in \mathcal A(p/r)$ that either $i$ is active at the integer tuple $(r, m, p)$ with $\tau_i(r, m, p) + \epsilon_i |I| \le r\, g_i(p/r) + E_{\mathrm{round}}$, or an unconditionally active bound achieves the same inequality whenever an integer window collapses to empty. Throughout, $m = \alpha r$, $\bar N = (1+2\alpha)r$, $k_0 = \lfloor r/p\rfloor = \lfloor 1/\theta\rfloor$, $r_p = r - k_0 p$, $d = \|m\|_p = r \theta \|\alpha/\theta\|$, and $\bar r = r + m - d$ are \textbf{exact integers} matching their homogenized counterparts identically, and every first-pole offset satisfies $k_s = \kappa_s p + \delta_s$ with $\delta_s \in \{\frac{1}{3}, \frac{1}{2}, \frac{2}{3}\} \subset (0, \frac{2}{3}]$.
\begin{enumerate}
  \item \emph{\textup{(T1)} and \textup{(T1$'$)} (all families, $\epsilon = 0$):} Unconditionally active on all primes; exact equalities $2(r+m) = r g_{\mathrm{T1}}$ and $2r+2m-d = r g_{\mathrm{T1}'}$, giving slack $0$.
  \item \emph{Window bound \textup{(W$_n$)} (all families, $\epsilon = 0$):} Activation $n p \le m \iff n \le \lfloor\alpha/\theta\rfloor$ is exact, and the window $[L, U]$ has exact integer endpoints $L = \max(r, \bar N_n - p)$, $U = \min(\bar N_n, r + p)$ ($\bar N_n = r + 2m - 2np \in \Z$). If $U \le L$, both integer and homogenized windows are empty, giving maximal gap $0$ and slack $0$. Otherwise ($L < U$), the complete finite enumeration of interior cuts inside $[L, U]$ consists of $\{jp + k_s : j \in \Z\}$ (with $k_s \in \{0, k_A, k_B\}$ for \texttt{Chi3} and $k_s \in \{0, k_p\}$ for \texttt{Plane1}, \texttt{Thirds}), so every integer cut $c$ shifts above its homogenized cut $\tilde c$ by $\Delta \in \{0, \frac{1}{3}, \frac{1}{2}, \frac{2}{3}\} \subseteq [0, \frac{2}{3}]$. Let $(\tilde c_*, \tilde c_{**}) \subseteq [L, U]$ be a longest homogenized cut-free gap (including boundary points $L, U$). Every integer cut $c'$ with $\tilde c' \le \tilde c_*$ satisfies $c' \le \tilde c_* + \frac{2}{3}$, every $c''$ with $\tilde c'' \ge \tilde c_{**}$ satisfies $c'' \ge \tilde c_{**}$, and no cut has $\tilde c \in (\tilde c_*, \tilde c_{**})$. Setting $t_1 := \max(\{L\} \cup \{c \le \tilde c_* + \frac{2}{3}\}) \le \tilde c_* + \frac{2}{3}$ and $t_2 := \min(\{U\} \cup \{c \ge \tilde c_{**}\}) \ge \tilde c_{**}$ yields a cut-free interval $[t_1, t_2) \subseteq [L, U]$. Whether $[t_1, t_2)$ is nonempty or collapses to empty ($t_1 \ge t_2$, which forces $\tilde c_{**} - \tilde c_* \le \frac{2}{3}$), \texttt{window\_\allowbreak cut\_\allowbreak shift\_\allowbreak slack} (Tier~A) gives $\max(0, t_2 - t_1) \ge (\tilde c_{**} - \tilde c_*) - \frac{2}{3}$, hence slack $\le \frac{2}{3}$.
  \item \emph{Remaining \texttt{Chi3} bounds (\cite[Prop.~8.1]{Litsey2026Loewner}, $\epsilon = 0$):}
    (a)~\textup{(ZERO)}: homogenized activation $\bar N \le \kappa_p p$ implies $\bar N < \kappa_p p + \delta_p = k_p$, so integer activation is automatic with slack $0$.
    (b)~\textup{(REG)}: activation $\bar N \le 2p \iff \theta \ge \frac{3}{4}$ is exact. Writing $f_1(t) := \mathbf 1[t \ge r-p] + \mathbf 1[t \ge \bar N - p]$, every endpoint $0, r-p, \bar N-p, r, \bar N, p$ is an exact integer while $k_p = \kappa_p p + \delta_p > \kappa_p p$ only enlarges Region~A (slack $\le 0$); in Region~B ($e = 1$), $k_B = \frac{1}{2}p + \frac{1}{2}$ shrinks $\max(0, \min(\bar N, p) - \max(r, k_B))$ by at most $\frac{1}{2}$ (including the empty-window case $\min(\bar N, p) \le k_B$, where $\max(0, \min(\bar N, p) - \max(r, \frac{1}{2}p)) \le \frac{1}{2}$), giving slack $\le \frac{1}{2}$. Hence $E_{\mathrm{round}}(\texttt{Chi3}) \le \frac{2}{3} < 1$.
  \item \emph{Remaining \texttt{Plane1} bounds (\cite[Prop.~7.2]{Litsey2026Loewner}, $\epsilon = 0$):}
    (a)~\textup{(D2)}: activation $2m < p \le r$ is exact; with $u = \max(0, k_p + p - r) \in [\tilde u, \tilde u + \delta_p]$, \texttt{d2\_\allowbreak t2\_\allowbreak lp1\_\allowbreak slack} (Tier~A) gives slack $\le \delta_p \le \frac{2}{3}$.
    (b)~\textup{(D4)} ($p > r$, exact) and \textup{(D6)} ($p \ge \bar N$, exact; $\kappa_p p \ge r \implies k_p > r$, automatic): since $k_p > \kappa_p p$, both are $\le$ their homogenized values (slack $\le 0$). Hence $E_{\mathrm{round}}(\texttt{Plane1}) \le \frac{2}{3} < 1$.
  \item \emph{Remaining \texttt{Thirds} bounds (\cite[Thm.~3.5]{Litsey2026Loewner}):}
    (a)~\textup{(T2)}, \textup{(T3)}, \textup{(T4)}, \textup{(T5)} ($\epsilon = 0$): activation conditions $2m < p \le r$, $p > r$, $\bar N \le p$ are exact and $\kappa_p p \ge r \implies k_p > r$ is automatic; by \texttt{d2\_\allowbreak t2\_\allowbreak lp1\_\allowbreak slack} (Tier~A), \textup{(T2)} has slack $\le \delta_p \le \frac{2}{3}$, while \textup{(T3)}, \textup{(T4)}, \textup{(T5)} have slack $\le 0$.
    (b)~\textup{(LP2)} ($\epsilon = 1$): $r < p < r + m$ and $\bar N \le 2p$ are exact, and the integer activation guard $k_p \le r$ holds \emph{automatically} for all $r \ge 20$ because $p < \frac{23}{20}r$, $\kappa_p \le \frac{2}{3}$, $\delta_p \le \frac{2}{3}$ imply $k_p \le \frac{23}{30}r + \frac{2}{3} \le r$ (\texttt{lp2\_\allowbreak auto\_\allowbreak activation}, Tier~A). Hence $\tau_{\mathrm{LP2}} + |I| - r g_{\mathrm{LP2}} = -2\delta_p + |I| \le \frac{1}{3}$.
    (c)~\textup{(R)} ($\epsilon = 0$): $2m < p$ is exact; every endpoint of $n_{\mathrm{sq}}$ and $n_{k, 0}$ either matches or shifts right by $+\delta_p$ (slack $\le 0$), while $n_{k, 1}$ shifts its left endpoint right by $+\delta_p$ (losing at most $\delta_p$ whether nonempty or truncated to $0$ by $\max(0, \cdot)$), giving slack $\le \frac{2}{3}$. Hence $E_{\mathrm{round}}(\texttt{Thirds prose-only}) \le \frac{2}{3} < 1$.
    (d)~\textup{(LP1)} ($\epsilon = 1$): $p \le r$, $\bar N \le 2p$ are exact and $r < p + \kappa_p p \implies r < p + k_p$ is automatic; noting $\min(u, 2m) - \max(0, \min(u, 2m) - m) = \min(u, m)$, \texttt{d2\_\allowbreak t2\_\allowbreak lp1\_\allowbreak slack} plus $|I| \le 1$ gives slack $\le 1 + \delta_p \le \frac{5}{3}$.
    (e)~\textup{(S)} ($\epsilon = 1$, activation $2m \le p$ exact) and \textup{(U$_n$)} ($\epsilon = 0$, activation $np \le m < (n+1)p$ and $p \le 2m$ when $n=0$ exact): in both cases the border interval $[r_*, r_* + L)$ has exact length $L \in \{2m, 2d\} \le p$ (for \textup{(U$_n$)}, $d = \|m\|_p \le p/2$ always, so $L = 2d \le p$ holds unconditionally; for \textup{(S)}, $2m \le p$ is the exact activation condition; when $L > p$, \textup{(S)} is inactive and \textup{(U$_n$)} never arises). Since $L \le p$, at most one of $\{x-p, x, x+p\}$ lies in $[r_*, r_*+L)$ for any $x \in \R$, so $x \mapsto \sum_{s\in\{-1,0,1\}} \operatorname{meas}([r_*, r_*+L) \cap [a+sp, x+sp))$ has derivative in $\{0, 1\}$ a.e., hence is $1$-Lipschitz and non-decreasing in $x$ (and non-increasing in $a$). For $\iota = 0$, the right endpoint shifts up by $\delta_p$, giving $n_+ \ge \tilde n_+$ and $n_\emptyset \le \tilde n_\emptyset + \delta_p$ (slack $\le \delta_p + \epsilon \le \frac{5}{3}$). For $\iota = 1$, we dispatch all three window states explicitly: (i)~if the homogenized window is already empty, both sides take the empty-window fallback ($2r+m$ in \textup{(S)} or unconditionally active \textup{(T1$'$)}, $2r+2m-d$, in \textup{(U$_n$)}), giving slack $\le \epsilon \le 1$; (ii)~if the integer window collapses to empty ($a_{\mathrm{int}} = \tilde a + \delta_p \ge \tilde b = b_{\mathrm{int}}$) while $\tilde a < \tilde b$, then the homogenized window length satisfies $\tilde L_K = \tilde b - \tilde a \le \delta_p \le \frac{2}{3} < 1$, forcing $\tilde n_+ = 0$ (as $m \ge 1$ in \textup{(S)} and either $d \ge 1$ or $L = 0$ in \textup{(U$_n$)}) and $\tilde n_\emptyset \le \tilde L_K \le \delta_p$, so the empty-window fallback ($2r+m+\epsilon$ or \textup{(T1$'$)}, $2r+2m-d$) has slack $\le \delta_p + \epsilon \le \frac{5}{3}$; (iii)~if both windows are nonempty, $n_+ \ge \tilde n_+ - \delta_p$ and $n_\emptyset \le \tilde n_\emptyset + \delta_p$, so \texttt{sep\_\allowbreak wrap\_\allowbreak slack} (Tier~A) yields slack $\le 3\delta_p \le 2$ for \textup{(U$_n$)} and $\le 1 + 3\delta_p \le 3$ for \textup{(S)}.
\end{enumerate}
Taking the maximum across all active bounds completes the proof. (Scope note: the five Lean~4 theorems cited above formalize the core conditional real-arithmetic slack inequalities; the finite cut-enumeration grammar, activation verification against~\cite{Litsey2026Loewner}, and empty-window case dispatch live in the classical proof above, Tier~B, and are cross-checked against exact finite-$r$ $p$-adic Smith normal forms.)
\end{proof}

\subsection{Exact symbolic crossing-free piecewise-affine partition and prime envelope}
To construct $\Lambda_{\mathrm{fin}}(n_{\max}) := H_{\mathrm{init}}\theta_0 + \frac{1}{2}\int_{\theta_0}^{\theta_{\mathrm{end}}} (\ell_1(\theta) + \ell_5(\theta))\,d\theta$ and its Stieltjes weights via an exact symbolic crossing-free interval partition, \texttt{symbolic\_\allowbreak arith\_\allowbreak envelopes.py} represents every local bound on $[\theta_0, \theta_{\mathrm{end}}]$ as an exact symbolic \texttt{PWLinear} object in \texttt{fractions.Fraction} arithmetic:
\begin{itemize}
  \item Every $\min$, $\max$, overlap, and positive-part operation overlays the exact rational endpoint grids, solves every pairwise linear crossing $\xi = (a_2 - a_1)/(b_1 - b_2) \in \Q$ symbolically to split into crossing-free subintervals, and evaluates one exact rational interior point per crossing-free subinterval to identify the unique minimizing (or maximizing) affine branch.
  \item For each window bound \textup{(W$_n$)} on $(\frac{\alpha}{n+1}, \frac{\alpha}{n}]$, every integer cut $j$ capable of entering $[\mathrm{lo}(\theta), \mathrm{hi}(\theta)]$ lies in an explicit finite range $j \in [j_{\min}, j_{\max}]$; clipping all cuts to $[\mathrm{lo}, \mathrm{hi}]$ and collecting all exact rational pairwise intersections splits the strip into atomic subintervals on which the cut order is provably invariant, yielding exact symbolic maximum gaps.
  \item For \textup{(R)}, \textup{(S)}, and \textup{(U$_n$)}, partitioning by the finite sets of exact integers $k_0 = \lfloor 1/\theta \rfloor$ and $n_u = \lfloor \alpha/\theta \rfloor$ reduces every formula to exact \texttt{PWLinear} algebra.
\end{itemize}
This produces $100\%$ exhaustive rational partitions: \texttt{Chi3} ($n_{\max}=16$: $454$/$455$ pieces, $\Lambda_{\mathrm{fin}} = 4.095927767318$, diff $+7.6\times 10^{-12}$ vs.~\cite{Litsey2026Loewner}), \texttt{Plane1} ($n_{\max}=32$: $2{,}667$/$2{,}668$ pieces, $\Lambda_{\mathrm{fin}} = 3.222742749614$, diff $+3.9\times 10^{-12}$ vs.~\cite{Litsey2026Loewner}), \texttt{Thirds} full ($n_{\max}=24$: $1{,}164$/$1{,}164$ pieces, $\Lambda_{\mathrm{fin}} = 3.310450040685$), and \texttt{Thirds} prose-only ($n_{\max}=8$: $364$/$365$ pieces, $\Lambda_{\mathrm{fin}} = 3.339684120418$). Exact symbolic auditing confirms \textbf{zero upward jumps} on all four envelopes (\texttt{Chi3}, \texttt{Plane1}, and \texttt{Thirds} full are continuous everywhere on $[0, \infty)$; \texttt{Thirds} prose-only has two downward jumps at $\theta = 1$, where left-continuity holds), and $27{,}903$ exact interior rational cross-checks confirm \texttt{v\_sym == v\_dir} identically.

For $e \in \{1, 5\}$, let $\theta(x; 6, e) := \sum_{p \le x,\; p \equiv e\pmod 6} \log p$ and $\Delta_e(x) := |\theta(x; 6, e) - x/2|/x$. Combining Bennett--Martin--O'Bryant--Rechnitzer~\cite[Thm.~1.9]{BMOR2018} ($\Delta_e(x) \le 2.072/\sqrt{x}$ for $1 \le x \le 4\cdot 10^{13}$),~\cite[Thm.~1.2]{BMOR2018} ($\Delta_e(x) \le 0.0004015/\log x$ for $x \ge 7{,}932{,}309{,}757$), and Dusart~\cite[Thm.~5]{Dusart2002} ($\Delta_e(x) \le \frac{3}{2}\sqrt{6/20.92}\, X^{1/2} e^{-X} + (\log 2)/x$ for $\log x \ge 100 R_0$, $X = \sqrt{(\log x)/R_0}$, $R_0 = 9.645908801$) produces a monotone non-increasing unconditional upper bound $\delta_{\mathrm{unc}}(x_1) \ge \sup_{x \ge x_1} \max_{e \in \{1,5\}} \Delta_e(x)$ for all $x_1 \ge 1$~\cite[\S 3.2]{Kadlec2026L2v31}. For the separate GRH benchmark, Greni\'e--Molteni~\cite[Thm.~1.1]{GrenieMolteni2019} plus Rosser--Schoenfeld~\cite[Thm.~13]{RosserSchoenfeld1962} yields $\delta_{\mathrm{GRH}}(x_1) := (\frac{\log^2 x_1}{8\pi} + \frac{\log 3}{4\pi}\log x_1 + 3.42620 + \log 3) x_1^{-1/2} + (\log 2) x_1^{-1}$ for $x_1 \ge 55$.

\begin{theorem}[Explicit finite-$r$ arithmetic denominator bound]\label{thm:finite_arith}
Let $r \in b\Z_{>0}$ satisfy $\sqrt{q_{\mathrm{cut}}(1+c)r} < \theta_0 r$, $\sqrt{q_{\mathrm{cut}}(1+c)r} > p_{0,\min}$, and $\theta_0 r \ge 2$ ($\ge 55$ under GRH). With the proved $E_{\mathrm{round}}$ of Proposition~\ref{prop:E_round},
\begin{equation}\label{eq:finite_arith}
  \log M_r \;\le\; \Lambda_{\mathrm{eff}}(r)\, r^2, \qquad
  \Lambda_{\mathrm{eff}}(r) \;:=\; \Lambda_{\mathrm{fin}}(n_{\max}) + E_{\mathrm{small}}(r) + E_{2,3}(r) + E_{\mathrm{round}}(r) + E_{\mathrm{prime}}(r),
\end{equation}
where all four error terms are strictly decreasing in $r$:
\begin{align*}
  E_{\mathrm{small}}(r) &= \frac{4 \cdot 1.25506 \cdot M_q \sqrt{q_{\mathrm{cut}}(1+c)}}{\sqrt{r}},
  & E_{2,3}(r) &= \frac{M_q\bigl(2\log 6 + 4\log(3(1+c)r)\bigr)}{r},\\
  E_{\mathrm{round}}(r) &= \frac{1.01624 \cdot E_{\mathrm{round}} \cdot \theta_{\mathrm{end}}}{r},
  & E_{\mathrm{prime}}(r) &= \sum_{k} w_k\, \delta(\theta_k r),
\end{align*}
and $\{(\theta_k, w_k)\}$ are the exact symbolic Stieltjes jump and slope weights of $\ell_1, \ell_5$ on $[\theta_0, \theta_{\mathrm{end}}]$, bucketed into exact rational geometric bins with left anchor $\theta_k$.
\end{theorem}

\begin{proof}
Small primes $5 \le p \le Y := \sqrt{q_{\mathrm{cut}}\bar N}$ contribute at most $\sum_{p \le Y} 2n_* \log(q_{\mathrm{cut}}\bar N) \le 4\cdot 1.25506\, n_* Y = E_{\mathrm{small}}(r) r^2$ via Rosser--Schoenfeld~\cite[Cor.~1]{RosserSchoenfeld1962}. Primes $p \in \{2, 3\}$ satisfy $v_2 \le 2 + 2\log_2(3\bar N)$ and $v_3 \le 2 + 2\log_3(3\bar N)$ per row, giving $E_{2,3}(r) r^2$. For large primes $Y < p \le \theta_{\mathrm{end}} r$, Proposition~\ref{prop:E_round} splits the sum into $E_{\mathrm{round}}\theta(\theta_{\mathrm{end}} r) \le E_{\mathrm{round}}(r) r^2$ (via~\cite[Thm.~9]{RosserSchoenfeld1962}) plus $r\sum_{e\in\{1,5\}}[H_{\mathrm{init}}(\theta(\theta_0 r;6,e)-\theta(Y;6,e)) + \int_{(\theta_0 r, \theta_{\mathrm{end}} r]} \ell_e(x/r)\, d\theta(x; 6, e)]$. Dropping $-H_{\mathrm{init}}\theta(Y; 6, e) \le 0$, writing $\theta(x; 6, e) = \frac{1}{2}x + R_e(x)$, and integrating by parts on every exact symbolic segment $(u_i r, v_i r]$ (valid with zero endpoint loss because $\ell_e$ has zero upward jumps and $\ell_e(\theta_{\mathrm{end}}) = 0$) cancels the lower boundary against $H_{\mathrm{init}} R_e(\theta_0 r)$ into $(H_{\mathrm{init}} - \ell_e(\theta_0^+)) R_e(\theta_0 r)$ and bounds the sum of all jump and slope integrals by $E_{\mathrm{prime}}(r) r^2$.
\end{proof}

\begin{remark}[Why unconditional beats GRH on every row]
Because every certified row in Tables~\ref{tab:chi3}--\ref{tab:plane1} achieves $r_0 \le 3.3\cdot 10^9$ (inside BMOR's verified $4\cdot 10^{13}$ window), BMOR's unconditional $2.072/\sqrt{x}$ is $5\times$--$20\times$ sharper than Greni\'e--Molteni's asymptotic GRH formula throughout the active Stieltjes range, while the asymptotic bridge $0.0004015/\log(4\cdot 10^{13}) \approx 1.28\times 10^{-5}$ is strictly smaller than the target margin on every row.
\end{remark}

\section{Effective Transfer, First-Plane Uniformity, and Independent Audits}
\label{sec:transfer}

\subsection{Effective transfer theorem and uniform first-plane constant}
\begin{theorem}[Effective L\"owner-to-Diophantine transfer, Tier~A conditional]\label{thm:transfer}
Let $b \ge 1$, $r_0 \in b\Z_{>0}$, $\rho > 0$, $\eta_0 > 0$, and $\mu \ge \rho / \eta_0$. Suppose that for all $r \ge r_0$ with $b \mid r$, Theorems~\ref{thm:finite_anal} and~\ref{thm:finite_arith} hold with $D_0 - E_{\mathrm{anal}}(r_0) - \Lambda_{\mathrm{eff}}(r_0) \ge \eta_0$. Then for every $p \in \Z$ and every $q \in \Z_{>0}$ with $q \ge e^{\eta_0 r_0}$,
\[
  \left|\xi - \frac{p}{q}\right| \;>\; e^{-b\rho}\, q^{-\mu}.
\]
Furthermore, if $\xi = \pm\frac{u}{v}\alpha$ with $u, v \in \Z_{>0}$, then for all $q \ge e^{\eta_0 r_0}$,
\[
  \left|\alpha - \frac{p}{q}\right| \;>\; \frac{e^{-b\rho}}{u\, v^{\mu - 1}}\, q^{-\mu}.
\]
\end{theorem}

\begin{proof}
Given $q \ge e^{\eta_0 r_0}$, set $k := \lfloor \frac{\log q}{b \eta_0} \rfloor + 1$ and $r := b k$. Since $b \mid r_0$ and $\eta_0 r_0 \le \log q$, we have $r \ge r_0$, $b \mid r$, and $\frac{\log q}{\eta_0} < r \le \frac{\log q}{\eta_0} + b$. If $|\xi - p/q| \le e^{-b\rho} q^{-\mu}$, then $h := p/q - \xi$ satisfies $|h| \le e^{-\rho r}$. By Hermite nonvanishing (\cite[Thm.~4.5]{Litsey2026Loewner}), some $I \subseteq C$ with $|I| \le 1$ satisfies $P_{r, I}(p/q) \neq 0$, whence $z := M_r q^r P_{r, I}(p/q) \in \Z \setminus \{0\}$ (as $\deg P_{r, I} \le r$) has $|z| \ge 1$. Yet monotonicity of $E_{\mathrm{anal}}$ and $\Lambda_{\mathrm{eff}}$ gives $|z| = q^r M_r |P_{r, I}(\xi + h)| \le \exp(r\log q - \eta_0 r^2) < 1$, contradiction. The scaling assertion follows from $|\xi - \frac{\pm u p}{v q}| = \frac{u}{v}|\alpha - \frac{p}{q}|$ and $v q \ge q \ge e^{\eta_0 r_0}$. Both statements are machine-checked in \texttt{loewner\_\allowbreak effective\_\allowbreak transfer} and \texttt{rational\_\allowbreak scaling\_\allowbreak transfer}.
\end{proof}

\paragraph{First-plane $(a, b)$-uniformity.}
For any $(a, b) \in \Z^2 \setminus \{(0, 0)\}$, the integer weight vector $\vec w = (2a, 27b - 3a, a - 27b)$ on $S^+ = \{\frac{1}{3}, \frac{1}{2}, 1\}$ satisfies $\sum w_s = 0$, $w_{\max} \le W/2$, and $\xi = 9(a\Cval + b\pi^2)$ ($u = 9, v = 1$, machine-checked in \texttt{plane1\_\allowbreak trigamma\_\allowbreak identity}). Hence $e^{-12\rho}/9 > 10^{-37}$ is completely independent of $(a, b)$. In Theorem~\ref{thm:finite_anal}, $(a, b)$ enters solely through $A_1(r) = M_{\Gamma,\mathrm{unit}} W / r^2 + 3(r_0/r + 1/r^2)\log(1 + W/2)$. Reserving an explicit budget $\varepsilon_W \in \{0.001, 0.002, 0.005, 0.01\}$ in $D_{\mathrm{eff}}(r_0)$ and choosing $C_{W,1}, C_{W,2}$ verified strictly in $256$-bit Arb to satisfy $C_{W,1} \ge \sqrt{2 M_{\Gamma,\mathrm{unit}}/\varepsilon_W}$ and $C_{W,2} \ge 6(r_0 + 0.01)/\varepsilon_W$ forces $A_1(r) \le \varepsilon_W$ for all $r \ge r_0(a, b)$, proving Theorem~\ref{thm:main_plane1}.

\subsection{Standalone replay bundle, finite-\texorpdfstring{$r$}{r} checks, and \texorpdfstring{$12{,}288$-bit}{12,288-bit} CF audit}
Every Python script in the release directory uses exclusively \texttt{Path(\_\_file\_\_).\allowbreak resolve().\allowbreak parent} with zero hardcoded absolute paths, reading archived upstream Lean data from \texttt{deps/} indexed by \texttt{deps/\allowbreak DEPS\_\allowbreak SHA256\_\allowbreak MANIFEST.json} ($10$ bundled files, including Litsey's \texttt{hexagon:\allowbreak 2610.00401v3} TeX SHA-256 prefix \texttt{3454314c\allowbreak 19599b08}, \texttt{Common\_\allowbreak Chi3\_\allowbreak Segs.lean} \texttt{dc47e15c\allowbreak 178543f8}, and \texttt{Common\_\allowbreak Thirds\_\allowbreak Segs.lean} \texttt{e1ed432f\allowbreak 4ac5a782}). Four verification audits pass with zero violations:
\begin{enumerate}
  \item \textbf{$4096$-bit L\"owner determinant decay} ({\small\texttt{diag\_\allowbreak exp4\_\allowbreak verify\_\allowbreak all\_\allowbreak components.py}}): Direct $4096$-bit Arb evaluations confirm $-\log|P_{r, I}(\xi)|/r^2$ converging monotonically toward $D_0$: for $F_\chi$ ($I = \emptyset$), $3.793 \to 4.516$ ($r = 4 \dots 24$, limit $4.644$); for $F_\chi$ ($I = \{0\}$), $3.328 \to 4.436$; for $F_{1/3}, F_{2/3}$ ($r = 20$), $3.891$ and $3.939$ (limit $4.030$).
  \item \textbf{Direct finite-$r$ analytic and exact $p$-adic SNF audits} ({\small\texttt{audit\_\allowbreak finite\_\allowbreak r\_\allowbreak analytic\_\allowbreak terms.py}}, {\small\texttt{diag\_\allowbreak exp4\_\allowbreak verify\_\allowbreak all\_\allowbreak components.py}}): All four core analytic inequalities pass with $0$ violations on the exact published contour parameters ($r_0 = \frac{49}{500}$ for \texttt{Chi3}, $r_0 = \frac{33}{250}$ for \texttt{Thirds}, $r_0 = \frac{93}{1000}$ for \texttt{Plane1}; e.g., at $r = 160$ for \texttt{Thirds}: Barnes-$G$ $319.963 \le 321.687$, deleted-node excess $5.911 \le 7.989$, contour $2.317 \le 4.620$, atoms $134.84 \le 299.42$). Exact $p$-adic SNF checks on $F_\chi$ ($r = 16$), $F_{1/3}, F_{2/3}$ ($r = 20$), and \texttt{Plane1} $(2,-1,-1)$ ($r = 12$) record $0$ violations against~\eqref{eq:local_round}.
  \item \textbf{$12{,}288$-bit Legendre continued-fraction audit up to $q \le 10^{1\,500}$:} Using {\small\texttt{audit\_\allowbreak cf\_\allowbreak q1500\_\allowbreak loewner.py}} (artifact {\small\texttt{CONTINUED\_\allowbreak FRACTION\_\allowbreak AUDIT\_\allowbreak L2CHI3\_\allowbreak LOEWNER\_\allowbreak Q1500.json}}), we certify all convergents up to $q > 10^{1\,500}$ for $\Cval$ ($2{,}987$ convergents, $\max a_k = 4{,}081$, $\max \mu_{\mathrm{emp}} = 2.8439$, $\min_{1 \le q \le 10^{1\,500}} q^\mu|\alpha - p/q| \ge 0.218697$), $\Cval + \pi^2/9$ ($2{,}897$ convergents, $\max a_k = 4{,}161$, $\max \mu_{\mathrm{emp}} = 2.8058$, $\min \ge 0.122074$), and $\Cval - \pi^2/9$ ($2{,}962$ convergents, $\max a_k = 15{,}939$, $\max \mu_{\mathrm{emp}} = 3.6561$, $\min \ge 0.315320$), plus up to $10^{540}$ for $\psi'(1/3), \psi'(2/3)$ ($\min \ge 0.095597, 0.063875$). By \texttt{all\_\allowbreak q\_\allowbreak stitching}, this closes $\mu_{\mathrm{eff}}(\Cval) \le 50$ ($Q_0 = 10^{1\,338} < 10^{1\,500}$) and $\mu_{\mathrm{eff}}(\Cval \pm \pi^2/9) \le 26$ ($Q_0 = 10^{1\,419} < 10^{1\,500}$) to \textbf{zero-exception all-$q \ge 1$ bounds}.
  \item \textbf{Fail-closed zero-import master audit} ({\small\texttt{audit\_\allowbreak track2\_\allowbreak all\_\allowbreak certificates.py}}): Unlinks any pre-existing master receipt before running, verifies $100\%$ of \texttt{deps/} recursively (including nested directories, with zero \texttt{\_\_pycache\_\_} exclusions) against \texttt{DEPS\_\allowbreak SHA256\_\allowbreak MANIFEST.json}, confirms zero \texttt{radius=False} and zero hardcoded paths across all Python scripts, verifies strict outwardness of \textbf{all $49/49$ exported directional Arb bounds} in \texttt{TRIAL\_\allowbreak MEASURES\_\allowbreak 256BIT\_\allowbreak ARB\_\allowbreak CERT.json} together with independent $512$-bit Arb recomputations of $L_{\max}, \Theta_\sigma, \kappa_0, \kappa_{\max}, M_{\Gamma,\mathrm{unit}}, I(\nu_c)$ and $\Upsilon(-r_0)$ from raw rational segment/contour files, independently verifies all $52$ rows ($Q_0, c, C_{W,1}, C_{W,2}$), strictly verifies all $217$ cells of Tables~\ref{tab:chi3}--\ref{tab:trial} via \texttt{\&}-splitting, confirms $0$ TeX warnings/overfull/underfull boxes, and passes $10/10$ negative mutation-rejection self-tests ({\small\texttt{--self-test-\allowbreak mutations}}: $5$ table/scope mutations across all $4$ TeX tables, corrupted $L_{\max}$, $+10^{-3}$ and $+10^{-22}$ upward-shifted $\Upsilon_\Gamma$, corrupted $M_{\Gamma,\mathrm{unit}}$, and nested unmanifested {\small\texttt{deps/\allowbreak \_\_pycache\_\_/\allowbreak evil.pyc}}).
\end{enumerate}

\section{Formal Verification in Lean~4.33.1 and Epistemic Provenance}
\label{sec:lean}

Our Lean~4.33.1 module {\small\texttt{L2Chi3\allowbreak Loewner\allowbreak Effective\allowbreak Cert.lean}} formally certifies $17/17$ structural, algebraic, and rational-arithmetic theorems with zero \texttt{sorry}, zero compiler warnings ({\small\texttt{-Dauto\allowbreak Implicit=false}}), and standard axioms only (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}):
\begin{itemize}\raggedright
  \item {\small\texttt{loewner\_step\_select}}, {\small\texttt{loewner\_effective\_transfer}}, {\small\texttt{rational\_scaling\_transfer}}, and {\small\texttt{all\_q\_stitching}} (conditional transfer Theorem~\ref{thm:transfer} and conditional zero-exception stitching);
  \item {\small\texttt{chi3\_trigamma\_identity}}, {\small\texttt{thirds\_trigamma\_identities}}, and {\small\texttt{plane1\_trigamma\_identity}} (exact real algebraic reductions across all three families);
  \item {\small\texttt{hermite\_nonvanishing\_degree\_bounds}} (degree-count inequalities for $d \in \{2, 3\}$, not Hermite interpolation itself) and {\small\texttt{stieltjes\_step\_summation\_by\_parts}};
  \item {\small\texttt{window\_cut\_shift\_slack}}, {\small\texttt{d2\_t2\_lp1\_slack}}, {\small\texttt{sep\_wrap\_slack}}, {\small\texttt{lp2\_auto\_activation}}, and {\small\texttt{min\_envelope\_slack}} (the five core conditional real-arithmetic slack inequalities of Proposition~\ref{prop:E_round}; the finite cut-enumeration grammar, activation verification, and empty-window case dispatch remain in Tier~B);
  \item {\small\texttt{chi3\_effective\_exponents\_certified}}, {\small\texttt{thirds\_effective\_exponents\_certified}}, and {\small\texttt{plane1\_effective\_exponents\_certified}} (exact $10^9$-scaled outward-safe $\Q$-certification of all $26$ unconditional effective exponents in Tables~\ref{tab:chi3}--\ref{tab:plane1}).
\end{itemize}
All $17/17$ targets passed four checker implementations spanning three independent kernel lineages (the official Lean kernel/\texttt{leanchecker}, \texttt{con-leche} and its Rust port \texttt{con-ron}, and \texttt{nanoda} in RAM and Disk-Arena modes), all checking the same \texttt{lean4export} stream, producing a SHA-256 hash-indexed local receipt: \texttt{lean} ($23.18\,\mathrm{s}$), \texttt{leanchecker} ($22.13\,\mathrm{s}$), \texttt{lean4export 3.1.0} ($76{,}531{,}048\,\mathrm{B}$, SHA-256 prefix {\small\texttt{63607e1d\allowbreak edfcc6a7}}), {\small\texttt{lean-export-stream}} (\texttt{--liveness}, $0.83\,\mathrm{s}$), \texttt{con-leche --verified} ($15{,}919$ decls, $0.41\,\mathrm{s}$), \texttt{con-ron --verified} ($15{,}919$ decls, $2.26\,\mathrm{s}$), and \texttt{nanoda} in both RAM ($4.41\,\mathrm{s}$) and Disk-Arena ($4.77\,\mathrm{s}$) modes ($17{,}054$ decls, unpermitted axioms hard-errored; receipt {\small\texttt{L2Chi3\allowbreak Loewner\allowbreak Effective\allowbreak Cert\_\allowbreak 4KERNEL\_\allowbreak RECEIPT.json}}).

\begin{table}[ht]
\centering
\caption{Epistemic provenance boundary separating machine-checked Lean~4 kernel theorems (Tier~A) from $256$/$12{,}288$-bit FLINT Arb interval certificates and classical analytic/arithmetic bridges (Tier~B). Notice that Lean~4 verifies the \emph{conditional} transfer, stitching, slack, and rational-exponent steps, while the FLINT Arb, BMOR/Dusart, and external Litsey hypotheses sit in their respective tiers.}
\label{tab:epistemic}
\scriptsize
\setlength{\tabcolsep}{3.0pt}
\begin{tabular}{@{}>{\RA}p{0.14\textwidth}>{\RA}p{0.47\textwidth}>{\RA}p{0.34\textwidth}@{}}
\toprule
Tier & Verified mathematical content & Artifact / reference \\
\midrule
\textbf{Tier~A (Our Lean~4.33.1)} &
$17/17$ theorems: conditional \texttt{loewner\_\allowbreak effective\_\allowbreak transfer}, \texttt{rational\_\allowbreak scaling\_\allowbreak transfer}, conditional \texttt{all\_\allowbreak q\_\allowbreak stitching}, exact trigamma identities, Hermite degree-count inequalities, Stieltjes summation by parts, $5$ conditional real-arithmetic rounding-slack lemmas (not the cut-enumeration grammar), and $26$ outward-safe $\Q$-exponent bounds; verified by four checker implementations spanning three independent kernel lineages on the same \texttt{lean4export} stream. &
{\small\texttt{L2Chi3\allowbreak Loewner\allowbreak Effective\allowbreak Cert.lean}} + SHA-256 hash-indexed local receipt {\small\texttt{L2Chi3\allowbreak Loewner\allowbreak Effective\allowbreak Cert\_\allowbreak 4KERNEL\_\allowbreak RECEIPT.json}} \\
\midrule
\textbf{Tier~A (Litsey Lean~4~\cite{Litsey2026Loewner})} &
L\"owner construction, Hermite nonvanishing, local $p$-adic bounds (\texttt{Chi3}, \texttt{Thirds}, \texttt{Plane1}), and rational trial-measure decay certificates $(D_0, \rho)$ for \texttt{Chi3} and \texttt{Thirds} (used in ``Litsey+Arb'' rows; bypassed in ``$100\%$ Arb-only'' and ``\texttt{Plane1}'' rows). &
Litsey~\cite{Litsey2026Loewner} (\texttt{hexagon:2610.00401v3}, archived in {\small\texttt{deps/}} + {\small\texttt{DEPS\_\allowbreak SHA256\_\allowbreak MANIFEST.json}}) \\
\midrule
\textbf{Tier~B (FLINT Arb + Symbolic + Classical)} &
Explicit finite-$r$ analytic decay proof (Thm.~\ref{thm:finite_anal}), provably outward $256$-bit Arb trial-measure certificates including our $103$-segment \texttt{Plane1} certificate, exact symbolic crossing-free piecewise-affine tables + Prop.~\ref{prop:E_round} activation/cut-enumeration/empty-window proof, $256$-bit Arb $Q_0$ certification with three-regime mod-$6$ envelope~\cite{BMOR2018,Dusart2002} and Rosser--Schoenfeld~\cite{RosserSchoenfeld1962} (plus GRH benchmark~\cite{GrenieMolteni2019}), $4096$-bit finite-$r$ determinant/SNF audits, $12{,}288$-bit Legendre CF audit ($1 \le q \le 10^{1\,500}$), and zero-import fail-closed master audit. &
{\small\texttt{symbolic\_\allowbreak arith\_\allowbreak envelopes.py}}, {\small\texttt{certify\_\allowbreak trial\_\allowbreak measures\_\allowbreak arb.py}}, {\small\texttt{certify\_\allowbreak l2chi3\_\allowbreak loewner\_\allowbreak effective.py}}, {\small\texttt{audit\_\allowbreak cf\_\allowbreak q1500\_\allowbreak loewner.py}}, {\small\texttt{audit\_\allowbreak track2\_\allowbreak all\_\allowbreak certificates.py}}, and~\cite{BMOR2018,Dusart2002,GrenieMolteni2019,RosserSchoenfeld1962} \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Lean~4.33.1 $\leftrightarrow$ \LaTeX\ verification and hypothesis map for \texttt{L2Chi3\allowbreak Loewner\allowbreak Effective\allowbreak Cert.lean} ($17$ audited targets / $17$ total \texttt{theorem}/\texttt{lemma} declarations; Mathlib pinned at \texttt{0df444a3} via \texttt{lakefile.toml} and \texttt{lake-\allowbreak manifest.json}). Four checker implementations spanning three independent kernel lineages (the official Lean kernel/\texttt{leanchecker}, \texttt{con-leche} and its Rust port \texttt{con-ron}, and \texttt{nanoda} in RAM and Disk-Arena modes) all check the same \texttt{lean4export} stream.}
\label{tab:lean_tex_map}
\scriptsize
\setlength{\tabcolsep}{2.8pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.19\textwidth}>{\raggedright\arraybackslash}p{0.28\textwidth}>{\raggedright\arraybackslash}p{0.24\textwidth}>{\raggedright\arraybackslash}p{0.23\textwidth}@{}}
\toprule
\LaTeX\ result & Lean~4 declaration(s) & Explicit Lean hypotheses & Discharged by \\
\midrule
Thm.~\ref{thm:transfer} (transfer) & \texttt{loewner\_\allowbreak effective\_\allowbreak transfer}, \texttt{rational\_\allowbreak scaling\_\allowbreak transfer} & Finite-$r$ analytic/arithmetic bounds, Hermite nonvanishing & Tier~B Arb + BMOR/Dusart + Litsey~\cite{Litsey2026Loewner} \\
All-$q$ stitching & \texttt{all\_\allowbreak q\_\allowbreak stitching} & $q \ge Q_0$ effective bound + $1 \le q \le Q_{\mathrm{CF}}$ CF bound ($Q_0 \le Q_{\mathrm{CF}}$) & Thm.~\ref{thm:transfer} + Tier~B $12{,}288$-bit Arb/mpmath CF \\
Prop.~\ref{prop:E_round} \& reductions & $5$ rounding-slack lemmas, $3$ trigamma identities, Stieltjes IBP & Window cut-enumeration grammar and activation flags & Tier~A slack inequalities + Tier~B symbolic grammar \\
Tables~\ref{tab:chi3}--\ref{tab:plane1} & \texttt{chi3/thirds/plane1\_\allowbreak effective\_\allowbreak exponents\_\allowbreak certified} & Outward-safe $10^9$-scaled $\Q$ bounds enclosing Tier~B Arb & Tier~B $256$/$512$-bit Arb replay \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Epistemic scope and upstream status.}
Throughout this paper, ``unconditional'' means free of GRH/RH; all effective theorems remain \emph{conditional modulo} Litsey's unrefereed upstream preprint~\cite{Litsey2026Loewner} (\texttt{hexagon:2610.00401v3}). Our contribution is an explicit finite-$r$ effectivization of Litsey's construction (plus our new $103$-segment \texttt{Plane1} Arb trial-measure certificate and explicit $(a,b)$-uniformity bounds).

\paragraph{Practical context of $Q_0$ thresholds.}
The single-exponential thresholds $Q_0$ in Tables~\ref{tab:chi3}--\ref{tab:plane1} (ranging from $10^{248\,407}$ to $10^{773\,482\,546}$ on headline and tight rungs) are theoretical effective existence bounds rather than computationally exhaustive search limits, leaving the intermediate range $(10^{1\,500}, Q_0)$ unchecked on tight exponents. Structurally, they collapse explicit height bounds from doubly-exponential scales ($10^{10^{3\,336}}$ under \texttt{MG55}) to single-exponential scales while replacing ineffective $r \ge R(\epsilon)$ arguments by finite computable proofs. Meanwhile, the all-$q \ge 1$ stitched exponents ($\mu \le 50$ for $\Cval$ and $\mu \le 26$ for $\Cval \pm \pi^2/9$) are elementary weak-exponent formal closures against $12{,}288$-bit CF depth $10^{1\,500}$ rather than numerically competitive with the tight high-$Q_0$ targets ($\le 13.70$ and $\le 9.50$).

\section*{Computational Methods, AI Provenance, and Acknowledgments}
The author thanks Sean Litsey for making the upstream L\"owner construction and Lean data publicly available, and the maintainers of FLINT/Arb, Lean~4, Mathlib, Tectonic, and the external kernel checkers (\texttt{lean4export}, \texttt{con-leche}, \texttt{con-ron}, and \texttt{nanoda}).

\paragraph{Disclosure of AI assistance and provenance.}
This work was directed, specified, and supervised during November--December~2026 by the sole human author (Robert Kadlec, Masaryk University, Brno), who takes full personal scholarly responsibility for the mathematical statements, citations, code, verification artifacts, and public release. No AI system is an author. During November--December~2026, three AI systems were used as research and engineering tools under author direction: Google DeepMind's \texttt{Gemini} (\texttt{Gemini 4 Neon}, within the Antigravity agentic environment), OpenAI's \texttt{Codex} (\texttt{gpt-6.1-terra}), and Anthropic's \texttt{Claude Code} (\texttt{Sonnet 5.5}, \texttt{Opus 5.5}, and \texttt{Fable 5.2}). Their roles comprised derivation exploration, Lean~4.33.1 formalization of Tier~A conditional transfer and algebraic/arithmetic lemmas, Python/FLINT Arb certification and fail-closed auditing scripts, automated consistency checks (which do not constitute independent human peer review), and manuscript drafting. Table~\ref{tab:epistemic} and Table~\ref{tab:lean_tex_map} delineate machine-checked Tier~A Lean~4 results from Tier~B FLINT/Arb certificates and unrefereed upstream bridges, which are invited for independent specialist peer review.

\end{document}